\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,enumitem,xcolor,tikz}
\usepackage[hidelinks,pdfusetitle]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{mainthm}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newtheorem{example}[theorem]{Example}
\newcommand{\PF}{\operatorname{PF}}
\newcommand{\Ap}{\operatorname{Ap}}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\NN}{\mathbb N}

\newcommand{\lean}[1]{\texttt{\detokenize{#1}}}
\newcommand{\ext}{E}
\newcommand{\val}{\operatorname{val}}
\newcommand{\tot}{\operatorname{tot}}
\newcommand{\sur}{\operatorname{sur}}
\newcommand{\slk}{\operatorname{slack}}
\newcommand{\iv}[1]{[\,#1\,]}
\usepackage{newunicodechar}
\newunicodechar{∀}{\ensuremath{\forall}}\newunicodechar{∃}{\ensuremath{\exists}}
\newunicodechar{→}{\ensuremath{\to}}\newunicodechar{↔}{\ensuremath{\leftrightarrow}}
\newunicodechar{∧}{\ensuremath{\wedge}}\newunicodechar{¬}{\ensuremath{\neg}}
\newunicodechar{≤}{\ensuremath{\le}}\newunicodechar{≠}{\ensuremath{\ne}}
\newunicodechar{∈}{\ensuremath{\in}}\newunicodechar{·}{\ensuremath{\cdot}}
\setlist{itemsep=2pt,topsep=4pt}
\title{The type of five-generated\\ nearly Gorenstein numerical semigroups}
\author{Keisuke Sato\\ \small Independent Researcher, Japan\\
\small \texttt{stksk310@gmail.com}\quad ORCID: 0009-0005-4230-0268}
\date{23 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Let $S$ be a nearly Gorenstein numerical semigroup with five minimal generators. We prove that its
type satisfies $t(S)\le 5$, and that $t(S)\le 4$ if $S$ is not almost symmetric. Both bounds are
attained. This answers affirmatively a question of Moscariello and Strazzanti, listed as Problem~20
in the problem collection of Moscariello and Sammartano; the bounds known before were $473$ in the
almost symmetric case and $40$ otherwise. In the almost symmetric case the proof rests on an exact
identity, obtained by counting supports over a reflected pair of pseudo-Frobenius numbers, which
forces every such pair to own a column of pure-power returns. In the other case a cycle argument
grades an Ap\'ery set and reduces the main branch to a statement on a two-item knapsack function.
The complete proof, including several finite case analyses that we do not reproduce on
paper, is formalized in the Lean~4 proof assistant.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}
A \emph{numerical semigroup} is a submonoid $S$ of $\NN$ with finite complement. Its
\emph{Frobenius number} is $F=\max(\ZZ\setminus S)$, its set of \emph{pseudo-Frobenius numbers} is
\[
 \PF(S)=\{f\in\ZZ\setminus S:\ f+s\in S\text{ for all }s\in S\setminus\{0\}\},
\]
and its \emph{type} is $t(S)=|\PF(S)|$. The type of $S$ is the Cohen--Macaulay type of the
semigroup ring $\Bbbk[[S]]$ over a field $\Bbbk$. A semigroup with three minimal generators has type at most two
\cite{Herzog}, but from four generators on the type is unbounded \cite{FGH}. Bounds reappear under
hypotheses close to the Gorenstein property. The semigroup $S$ is \emph{almost symmetric} if
\begin{equation}\label{eq:AS}
 x\notin S,\ F-x\notin S\ \Longrightarrow\ x\in\PF(S)\qquad(x\in\ZZ),
\end{equation}
which is the numerical counterpart of almost Gorenstein rings \cite{BF}, and it is \emph{nearly
Gorenstein} if for each minimal generator $h$ there is $\eta_h\in\PF(S)$ with
\begin{equation}\label{eq:NG}
 h+\eta_h-f\in S\qquad\text{for all }f\in\PF(S),
\end{equation}
which expresses that the trace of the canonical module contains the maximal ideal
\cite{HHS,MS21}. Every almost symmetric semigroup is nearly Gorenstein.

For four generators the type is at most three, first for almost symmetric semigroups
\cite{M16} and then for all nearly Gorenstein ones \cite{MS21}. For five generators Moscariello and
Strazzanti asked in \cite[Question~4.2]{MS21} whether $t(S)\le5$, with equality only if $S$ is
almost symmetric. The question is Problem~20 of the collection \cite{MSa}. It was known that
$t(S)\le473$ if $S$ is almost symmetric \cite{M23} and $t(S)\le40$ if it is not \cite{MS25}. Our
result is the answer.

\begin{mainthm}\label{thm:main}
Let $S$ be a nearly Gorenstein numerical semigroup with exactly five minimal generators. Then
$t(S)\le5$. If $S$ is not almost symmetric, then $t(S)\le4$.
\end{mainthm}

\begin{example}\label{ex:sharp}
Both bounds are attained. The semigroup $\langle15,19,20,24,32\rangle$ is almost symmetric with
$\PF=\{25,28,33,36,61\}$. The semigroup $\langle12,14,15,17,25\rangle$ has $\PF=\{13,22,33,35\}$; it
is nearly Gorenstein, with $\eta_h=35,33,35,33,35$ in the order of the generators, and it is not
almost symmetric, since $2$ and $35-2=33$ are not in $S$ but $2\notin\PF(S)$.
\end{example}

Let $A(e)$ be the supremum of the types of almost symmetric semigroups with $e$ minimal generators.
Then $A(3)=2$ and $A(4)=3$, and whether $A(e)$ is finite is open for $e\ge6$
\cite[Problems~18 and~19]{MSa}.

\begin{corollary}
$A(5)=5$. If $\Bbbk[[S]]$ is a nearly Gorenstein semigroup ring of embedding dimension
five, its Cohen--Macaulay type is at most five, and it is at most four unless the ring is almost
Gorenstein.
\end{corollary}

\subsection*{The proof and how it is presented}
Write $G$ for the set of the five minimal generators and $P=\PF(S)\setminus\{F\}$. The two halves
of Theorem~\ref{thm:main} are proved separately, each by contradiction.

\emph{Almost symmetric case.} Here $p\mapsto F-p$ is an involution of $P$, and we call its orbits
\emph{colours}. For $p\in P$ and $i\in G$ the element $p+i$ lies in $S$. When it is a multiple of a
single generator $x$ in every factorization, it equals one particular multiple $D_x$ that depends
only on $x$, and we place $p$ in \emph{column} $x$. Thus there are five columns, and a type of at
least six means that they carry at least three colours. A trichotomy for the differences $p+i-j$
yields a weighted count over the ten rows $p+i$, $F-p+i$, and the result
(Theorem~\ref{thm:identity}) is an equality
\[
 \text{surplus}+\text{slack}=2\cdot\#\{\text{columns used by this colour alone}\}.
\]
It implies at once that a column receives at most three rows, and that at most one column receives
three. Its case of equality is rigid enough to be classified, which shows that every colour does own
a column (Theorem~\ref{thm:own}). With only five columns available, very few arrangements of the
colours survive (Section~\ref{sec:two}).

\emph{Remaining case.} If $S$ is nearly but not almost symmetric, one finds generators $c<k$ and
$g\in\PF(S)$ with $K:=F+c=g+k$. If the three other generators can use a common $\eta$ in
\eqref{eq:NG}, then the elements of an Ap\'ery set that avoid $c$ and $k$ can be graded, one in each
degree. That the grading is additive is the main point, and it follows from the absence of short
cycles in a relation on the three generators. The elements coming from $P$ then correspond to the
defects of a knapsack function with two items, and Lemma~\ref{lem:knap} shows that they form one
reflection orbit. If there is no common $\eta$, a different argument applies
(Section~\ref{sec:exchange}).

\emph{Status of the individual steps.} Theorem~\ref{thm:main} is formalized in Lean~4; see
Section~\ref{sec:lean}. The present text contains complete conventional proofs of the
arguments just described, except for seven statements. These are marked \textsf{[Lean]} and listed
in Table~\ref{tab:lean}. Each is stated in full, and we describe the idea of its proof, but for the
proof itself we refer to the formal development. Four of the seven are long case
analyses, partly written by programs. The other three involve finite certificates, more than fifty thousand in all, which are
checked by a verified procedure inside Lean. No step relies on a search over a bounded range of
semigroups, and no bound on the generators, on coefficients or on the number of factorizations is
assumed anywhere.

\begin{table}[ht]\centering\small
\begin{tabular}{llll}\toprule
Statement & Content & Kind & Lean name\\\midrule
Theorem~\ref{thm:nocross} & no crossing of two colours & case analysis & \lean{crossFree113}\\
Theorem~\ref{thm:three} & no column with three entries & case analysis & \lean{twoInputs132}, \lean{lastCase115}\\
Theorem~\ref{thm:lone} & no isolated midpoint & case analysis & \lean{isolatedType}\\
Theorem~\ref{thm:exchange} & no common label: $t(S)\le4$ & case analysis & \lean{exchangeCase119}\\
Theorem~\ref{thm:twice} & each colour occurs twice & certificates & \lean{twiceOfCore128}, \lean{core132}\\
Theorem~\ref{thm:nn} & thin colours, no midpoint & certificates & \lean{nn129}\\
Theorem~\ref{thm:mn} & thin colours, with midpoint & certificates & \lean{mn129}\\\bottomrule
\end{tabular}
\caption{The statements whose proofs are given only in the formal development.}\label{tab:lean}
\end{table}

\section{Preliminaries}\label{sec:prelim}
Throughout, $S\ne\NN$ is a numerical semigroup with Frobenius number $F>0$, $G$ is its set of minimal
generators and $P=\PF(S)\setminus\{F\}$. A minimal generator is not a sum of two nonzero elements of
$S$. All pseudo-Frobenius numbers are positive. Indeed, let $f\in\PF(S)$ be negative, let $m$ be the smallest minimal generator and $h$ another one. Then $f+m\in S$ is smaller than $m$, so $f=-m$ and $h-m=f+h\in S$, which is impossible. We write $\iv{\cdot}$ for the indicator of a condition. For $v\in\ZZ$ put
\[
 U(v)=\{z\in G:\ v-z\in S\}.
\]
If $v\in S$, this is the set of generators that occur in at least one factorization of $v$; we say
that $v$ \emph{uses} $z$ if $z\in U(v)$. Two elements of $U(v)$ need not occur in a common
factorization.

\begin{lemma}\label{lem:basic}
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $f\ne f'$ are in $\PF(S)$, then $f-f'\notin S$.
\item An integer $f\notin S$ is in $\PF(S)$ if and only if $f+h\in S$ for all $h\in G$.
\item If $x\in\ZZ\setminus S$, there is $f\in\PF(S)$ with $f-x\in S$.
\end{enumerate}
\end{lemma}
\begin{proof}
If $f-f'\in S$ then it is a nonzero element of $S$, and $f=f'+(f-f')\in S$, which is false. Part (b)
is clear. For (c) take $f$ to be the largest element of $(x+S)\setminus S$, a nonempty set that is
bounded above.
\end{proof}

\begin{lemma}\label{lem:tri}
Let $S$ be almost symmetric. Then $p\mapsto F-p$ is an involution of $P$. For
$p\in P$ and $i,j\in G$,
\begin{equation}\label{eq:tri}
 \iv{j\in U(p+i)}+\iv{i\in U(F-p+j)}+\iv{p+i-j\in P}=1 .
\end{equation}
\end{lemma}
\begin{proof}
Let $p\in P$. Then $F-p\notin S$ by Lemma~\ref{lem:basic}(a), and $F-(F-p)=p\notin S$, so
$F-p\in\PF(S)$ by \eqref{eq:AS}. It is not $F$ because $0\in S$. Now put $u=p+i-j$, so that
$F-u=F-p+j-i$. Not both of $u$ and $F-u$ are in $S$, since their sum is $F$. If neither is, then
$u\in\PF(S)$ by \eqref{eq:AS}, and $u\ne F$ since $F-u\ne0$. If $u\in P$, then neither $u$ nor $F-u$
is in $S$.
\end{proof}

\begin{lemma}\label{lem:asng}
$S$ is almost symmetric if and only if $F+h-f\in S$ for all $h\in G$ and $f\in\PF(S)$. In particular
almost symmetric semigroups are nearly Gorenstein.
\end{lemma}
\begin{proof}
If $S$ is almost symmetric and $f\in P$, then $F-f\in P$ and $F-f+h\in S$. For $f=F$ the claim is
trivial. Conversely assume the condition, and let $x,F-x\notin S$. Choose $f\in\PF(S)$ with
$f-(F-x)\in S$. For $h\in G$ we get $x+h=(F+h-f)+(f-F+x)\in S$. Hence $x\in\PF(S)$.
\end{proof}

\paragraph{Critical multiples and columns.} For $x\in G$ let $\alpha_x\ge2$ be the least positive
integer such that $\alpha_xx$ is a sum of generators different from $x$. Put
\[
 D_x=(\alpha_x-1)x .
\]
The only factorization of $D_x$ is the obvious one: from any other one we could cancel $x$ and find a
smaller multiple of $x$ that is a sum of other generators. So $U(D_x)=\{x\}$.

\begin{lemma}\label{lem:pure}
Let $p\in P$ and $i\in G$ with $U(p+i)=\{x\}$. Then $p+i=D_x$.
\end{lemma}
\begin{proof}
Write $p+i=mx$. If $m\ge\alpha_x$, then $mx$ uses a generator other than $x$. Hence $m\le\alpha_x-1$.
Moreover $i\ne x$, since otherwise $p=p+i-x\in S$. As $p\in\PF(S)$ we have
$(m+1)x=i+(p+x)$ with $p+x\in S$. Cancelling the copies of $x$ in a factorization of the right side
that contains $i$ leaves a positive multiple of $x$, at most $(m+1)x$, that is a sum of other
generators. So $m+1\ge\alpha_x$.
\end{proof}

We call the pairs $(p,i)\in P\times G$ \emph{rows}. A row is \emph{pure} if $|U(p+i)|=1$ and
\emph{mixed} otherwise. A pure row with $U(p+i)=\{x\}$ is an \emph{entry} of \emph{column} $x$, with
\emph{label} $p$. By Lemma~\ref{lem:pure} the entries of column $x$ correspond to
\[
 K_x=\{i\in G:\ D_x-i\in P\},
\]
the entry of $i\in K_x$ having label $D_x-i$. In particular the labels in one column are distinct.

\section{Almost symmetric semigroups: the set-up}\label{sec:as}
From here to the end of Section~\ref{sec:two}, $S$ is almost symmetric with $|G|=5$. We first
exclude differences of generators from $P$. This was a hypothesis in earlier forms of the counting
argument; here it is a theorem.

\begin{theorem}\label{thm:unit}
If $y-x\in P$ for some $x,y\in G$, then $|P|\le4$, and hence $t(S)\le5$.
\end{theorem}
\begin{proof}
Let $M=|P|$ and $p_0=y-x\in P$. For $d\in\ZZ$ put $K(d)=\{i\in G:d-i\in P\}$, $k=|K(d)|$ and
$u=|U(d)|$. We sum over the finitely many $d$ with $k>0$, and all these $d$ are in $S$. The sets
$K(d)$ and $U(d)$ are disjoint, and by Lemma~\ref{lem:pure} the number $A$ of $d$ with $u=1$ is at
most $5$.

\emph{Two counts.} Sum \eqref{eq:tri} over all $p\in P$ and all $i\ne j$. The first two terms
contribute $\sum_dku$ each and the third contributes $\sum_dk(k-1)$, so $20M=\sum_d(2ku+k(k-1))$.
Next sum \eqref{eq:tri} over $p\in P$ and $i\ne j$ with $j=y$ fixed. This gives
$4M=\sum_d\bigl(k\iv{y\in U(d)}+(u+k-1)\iv{y\in K(d)}\bigr)$. Since $\sum_dk=5M$ and
$\sum_d\iv{y\in K(d)}=M$, we obtain
\begin{equation}\label{eq:unit1}
 \sum_dc(d)=A,\qquad
 2M=\sum_d\bigl(k\iv{y\in U(d)}+(u+k-3)\iv{y\in K(d)}\bigr),
\end{equation}
where $c(d)=\binom{k-1}2$ if $u=1$ and $c(d)=k(u-2)+\binom k2$ if $u\ge2$. We compare the two sums
term by term. If $y\in K(d)$, then $u+k-3\le c(d)$. If $y\in U(d)$ and $u\ge3$, then $k\le c(d)$.
Since $y=p_0+x$ and $U(y)=\{y\}$, the only $d$ with $U(d)=\{y\}$ is $d=y$. Let $r=|K(y)|$, and let
$L$ be the sum of $k$ over all $d$ with $y\in U(d)$ and $u=2$. Then
\begin{equation}\label{eq:unit2}
 2M\le A+r-\tbinom{r-1}2+L .
\end{equation}
If $d\ne y$ uses $y$, then $K(y)\subseteq U(d)$, because $d-i=(d-y)+(y-i)$ with
$d-y\in S\setminus\{0\}$ and $y-i\in P$. If $r\ge2$ this gives $u\ge3$ for all such $d$. So
$L=0$ and $2M\le7$. From now on let $r=1$, that is $K(y)=\{x\}$. Then $L$ is the number of rows
$(p,h)$ with $U(p+h)=\{x,y\}$, and $h$ is one of the three generators other than $x,y$. Also $2y=x+(p_0+y)$ uses both $x$ and $y$.

\emph{Case 1: $2y$ uses a third generator.} Consider a row counted by $L$. A factorization of $p+h$
that contains $y$ contains it only once, so $p+h=y+bx$ with $b\ge1$. Two rows with the same $h$ and
different $b$ would give two elements of $P$ whose difference is in $S$. So $L\le3$, and
$2M\le9$ by \eqref{eq:unit2}.

\emph{Case 2: $U(2y)=\{x,y\}$.} A factorization of $2y$ containing $x$ cannot contain $y$, so
$2y=Hx$. As $x$ and $y$ are minimal generators, $H$ is odd and $H\ge3$, and we can write $x=2g$,
$y=Hg$. Let $D=2y-x=p_0+y=(H-1)x$. Every factorization of $D$ becomes one of $2y$ on adding $x$, and
$D-y=p_0\notin S$. So $U(D)=\{x\}$. If $i\in K(D)$, then $2y=i+(D-i+x)$ uses $i$, and
$D-x\in S$ shows $i\ne x$. So $K(D)=\{y\}$. The term of $D$ in the second sum of \eqref{eq:unit1} is
$-1$ while $c(D)=0$. This improves \eqref{eq:unit2} to $2M\le A+L\le5+L$.

Every $p$ in a row $(p,h)$ counted by $L$ satisfies $p\equiv-h\pmod g$. A residue class modulo $g$
contains at most two elements of $\PF(S)$, since among three of them two differ by a multiple of
$2g=x$. Hence $L\le6$ and $M\le5$. Suppose that $M=5$. Then $L\ge5$. The even multiples of $g$ and the
odd multiples $\ge Hg$ are in $S$, and the smaller odd multiples differ from $p_0=(H-2)g$ by
multiples of $x$. So $p_0$ is the only element of $P$ divisible by $g$. By reflection $q=F-p_0$ is
the only element of $P$ in its class. Since $2p_0\in S$ we have $q\ne p_0$. As $M$ is odd,
$F/2\in P$, and $P=\{p_0,q,F/2,v,F-v\}$ with five distinct elements. If $F/2\equiv v$, then also
$F/2\equiv F-v$, which gives three elements in one class. So $v$ and $F-v$ are the only two elements
of $P$ that can be congruent. As $L\ge5$, there are two generators $s\ne t$ outside $\{x,y\}$ such
that all four of $v+s,F-v+s,v+t,F-v+t$ have support $\{x,y\}$. In particular
$s\equiv t\pmod g$. By \eqref{eq:tri}, $v+s-t\in P$ and
$v+t-s\in P$. Together with $v$ these are three elements in one class, a contradiction. So $M\le4$.
\end{proof}

\begin{definition}\label{def:large}
We say that $S$ is \emph{large} if it is almost symmetric with $|G|=5$ and $t(S)\ge6$, that is,
$|P|\ge5$. The goal is to show that no large semigroup exists.
\end{definition}

If $S$ is large, no difference of two generators is in $P$, by Theorem~\ref{thm:unit}. The orbits
$\{p,F-p\}$ in $P$ are called \emph{colours}. If $F/2\in P$, its colour is the \emph{midpoint}
colour; it has one element, and all other colours have two. There are at least three colours. A
colour \emph{occurs} in column $x$ if one of its elements is a label there. A column is
\emph{exclusive} for a colour if it is nonempty and all its labels belong to this colour. An
exclusive column has at most two entries, because labels in a column are distinct.

\section{Two colours do not cross}\label{sec:nocross}
\begin{theorem}[\textsf{Lean}]\label{thm:nocross}
Let $S$ be large. Let $p\in P$ and $i\ne j$ in $G$ be such that $(p,i)$ and $(F-p,j)$ are both pure.
If $p+i-j\in P$, then $p+i-j=F-p$.
\end{theorem}

So if two pure rows of a colour are related by the third alternative in \eqref{eq:tri}, then
they lie in the same column. The statement fails for type five, and the proof must
use a pair of $P$ that is not visible in the configuration.

\begin{example}
Let $S=\langle20,23,24,27,32\rangle$. Then $F=85$ and $P=\{28,36,49,57\}$, and $S$ is almost
symmetric of type five. Here $28+32=3\cdot20$ and $57+24=3\cdot27$ are pure, and
$28+32-24=36\in P$, but $36\ne57$.
\end{example}

\noindent\emph{Outline of the proof.} Suppose the conclusion fails. The two rows lie in
different columns, and after naming the generators suitably we have $G=\{a,b,x,y,c\}$ and
\[
 A=D_x=\kappa x,\quad B=D_y=\lambda y,\quad \kappa,\lambda\ge2,\quad A\ne B,\quad A+B=F+a+b,
\]
with $A-a,\ A-b,\ B-a,\ B-b\in P$. Consider for $s\in\{a,b\}$ the set $T_s$ of lattice points $(u,v)$ in the
box $0\le u\le\kappa$, $0\le v\le\lambda$ with $ux+vy-s\in S$. By \eqref{eq:AS}, a point of the box
is in $T_a$ or its opposite point $(\kappa-u,\lambda-v)$ is in $T_b$, but never both, unless
$ux+vy-a$ belongs to $P$; in that case neither holds. Substituting relations from one of these sets into the other shows that the two
staircases bounding $T_a$ and $T_b$ have only a few minimal points, and that there are three
shapes. In the first, $x+y$ uses $a$ or $b$. Comparing the number of elements of $\Ap(S,b)$, which
can be computed from all factorizations of $F+b$, with the determinant of three relations then gives
a contradiction. In the other two shapes, both staircases have two corners up to one step.
The steps are removed by a threshold argument. In the remaining flat case one takes a pair
$p,F-p$ of $P$ outside the four corner values, which exists because $|P|\ge5$, compares
factorizations of $p+a$ and $F-p+a$ with fewest copies of $c$, and reaches a contradiction.
The formal proof ends with the theorem \lean{crossFree113}. \hfill$\diamond$

\section{An identity for colours}\label{sec:count}
In this section $S$ is large. The argument uses only the trichotomy \eqref{eq:tri} and
Theorem~\ref{thm:nocross}. For $p\in P$ and $i,j\in G$ let
\[
 w(p,i,j)=2\,\iv{j\in U(p+i)}+\iv{(p,i)\text{ pure},\,i\ne j}\bigl(\iv{p+i-j\in P}
 +\iv{p+i-j\in P\setminus\{F-p\}}\bigr),
\]
and let $\val(p,i)=\sum_jw(p,i,j)$ and $\tot(p)=\sum_i\val(p,i)$.

\begin{lemma}\label{lem:opp}
For $p\in P$ and $i,j\in G$ we have $w(p,i,j)+w(F-p,j,i)\le2$, and $w(p,i,i)=0$. Hence
$\tot(p)+\tot(F-p)\le40$.
\end{lemma}
\begin{proof}
Since $p\notin S$ we have $i\notin U(p+i)$, so $w(p,i,i)=0$. Let $i\ne j$. If $p+i-j\notin P$, then also
its reflection $F-p+j-i\notin P$. Only the first terms contribute, and by \eqref{eq:tri} exactly one of
them equals $2$. If $p+i-j\in P$, the first terms vanish by \eqref{eq:tri}. If both rows are pure,
Theorem~\ref{thm:nocross} gives $p+i-j=F-p$. Then also $F-p+j-i=p$, so each of the two weights is $1$. If at most
one row is pure, the sum is at most $2$. There are $20$ ordered pairs $i\ne j$.
\end{proof}

\begin{lemma}\label{lem:val}
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $(p,i)$ is mixed, then $\val(p,i)=2|U(p+i)|\ge4$.
\item If $(p,i)$ is an entry of a column with $n$ entries, then $\val(p,i)=2n-\varepsilon$. Here
$\varepsilon=1$ if $p\ne F-p$ and $F-p$ is also a label of this column, and $\varepsilon=0$ otherwise.
\end{enumerate}
\end{lemma}
\begin{proof}
Part (a) is the definition. In (b) the first term of $w$ contributes $2$. The second is $1$ for the
$n-1$ elements $j\ne i$ of $K_x$. The third is $1$ for the same $j$, except
the one whose label is $F-p$, if there is one.
\end{proof}

The \emph{surplus} and the \emph{debt} of a row are $\max(0,\val-4)$ and $\max(0,4-\val)$.
For a colour $\{p,F-p\}$ let $\sur$ be the sum of the surpluses of its rows (ten rows, or five for
the midpoint), and let
\[
 \slk=40-\tot(p)-\tot(F-p)\quad(p\ne F-p),\qquad \slk=20-\tot(p)\quad(p=F-p).
\]

\begin{theorem}\label{thm:identity}
Let $S$ be large. For every colour, $\slk\ge0$ and
\begin{equation}\label{eq:identity}
 \sur+\slk=2\cdot\#\{\text{exclusive columns of the colour}\}.
\end{equation}
\end{theorem}
\begin{proof}
The slack is nonnegative by Lemma~\ref{lem:opp}. Since $\val-4$ is surplus minus debt and the average
of $\val$ allowed by Lemma~\ref{lem:opp} is $4$, the left side of \eqref{eq:identity} is the sum of
the debts of the rows of the colour. By Lemma~\ref{lem:val} a row with positive debt is pure, and
either $n=1$, with debt $2$, or $n=2$ and $\varepsilon=1$, with debt $1$. In both cases its column is
exclusive. Conversely, an exclusive column has either one entry, of debt $2$, or two entries with
labels $p\ne F-p$, of debt $1$ each. So each exclusive column of the colour contributes exactly~$2$.
\end{proof}

\begin{corollary}\label{cor:three}
In a large semigroup every column has at most three entries, and at most one column has three.
\end{corollary}
\begin{proof}
Sum \eqref{eq:identity} over all colours. The total surplus is at most twice the number of all
exclusive columns, and columns with three or more entries are not exclusive. If a column has $n\ge4$
entries, each has surplus at least $2n-5\ge3$. The total surplus is then at least $12$, but there are at most four
exclusive columns. If a column has three entries, then at most two of
them carry complementary labels, so the surplus of the column is at least $1+1+2=4$. Two such columns
would give a total of at least $8$, with at most three exclusive columns.
\end{proof}

\begin{theorem}\label{thm:own}
In a large semigroup every colour has an exclusive column.
\end{theorem}

The proof is given in Appendix~\ref{app:own}. Its starting point is the equality case of
Theorem~\ref{thm:identity}. If a colour $\{p,F-p\}$ has no exclusive column, then all its rows have
value exactly $4$ and equality holds everywhere in Lemma~\ref{lem:opp}. For a non-midpoint colour the rows of $p$ then
define a directed graph on the five generators with all in- and out-degrees $2$, and the rows of $F-p$
define its reversed complement. There are only four such graphs up to isomorphism, and
each is excluded by comparing coefficients. In particular every colour occurs in some column.

\section{A column with three entries}\label{sec:three}
\begin{theorem}[\textsf{Lean}]\label{thm:three}
In a large semigroup no column has three entries.
\end{theorem}
We prove here the restrictions from which the case analysis starts. Let $x$ be a column with three
entries, and let $E(C)$ be the number of exclusive columns of a colour $C$.

\begin{lemma}\label{lem:six}
$E(C)\le2$ for every colour $C$, and $E(C)=2$ for at most one colour.
\end{lemma}
\begin{proof}
Column $x$ is not exclusive, so there are at most four exclusive columns. There are at least three
colours, and each has at least one by Theorem~\ref{thm:own}.
\end{proof}

\begin{lemma}\label{lem:wide}
Let $(p,i)$ be an entry of column $x$ and $j\in G\setminus\{i\}$, and let $C=\{p,F-p\}$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $|U(F-p+j)|\ge3$, then $E(C)=2$. In any case $|U(F-p+j)|\le3$.
\item If $j$ is the generator of another entry of column $x$ and its label is not $F-p$, then
$|U(F-p+j)|=2$.
\item If $(r,j)$ is another entry of column $x$ and $a,b\in G\setminus\{i,j\}$, then $F-p+a$ and
$F-r+b$ do not both have support of size at least $3$.
\end{enumerate}
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:val} the row $(p,i)$ has surplus at least $1$, and a row whose support has size
$m\ge2$ has surplus $2m-4$.

(a) If $m=|U(F-p+j)|\ge3$, then $2E(C)\ge\sur\ge1+2m-4\ge3$. So $E(C)=2$ by Lemma~\ref{lem:six}, and then
$2m-3\le4$ gives $m\le3$.

(b) Let $p'=D_x-j$ be the label. Then $p+i-j=p'\in P$ and $p'\ne F-p$, so $(F-p,j)$ is not pure by
Theorem~\ref{thm:nocross}. We have $F-p'+i=F-D_x+i+j=F-p+j$. If this element had support of size at least $3$, then (a) applied to
both $(p,i)$ and $(p',j)$ would give $E=2$ for two different colours.

(c) If $r\ne F-p$, the colours of $p$ and $r$ differ, and both would have $E=2$ by (a). If $r=F-p$, the
four rows $(p,i),(r,j),(r,a),(p,b)$ are distinct and belong to the same colour, and their surplus is at least
$1+1+2+2=6>4\ge2E(C)$.
\end{proof}

Let $I=K_x=\{a,b,c\}$, let $d$ be the fifth generator, so $G=I\cup\{d,x\}$, and put $A=D_x=\kappa x$,
\[
 p_i=A-i,\qquad W=F-A+d ,\qquad\text{so that}\quad F-p_i+d=W+i\qquad(i\in I).
\]

\begin{proposition}\label{prop:W}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $W\in S\setminus\{0\}$, $d\notin U(W)$ and $W-A\notin S$.
\item At least two of $W+a,W+b,W+c$ have support of size at most $2$.
\item Either $U(W)=\{y\}$ with $y\ne d$, or $U(W)=U(W+i)=U(W+j)=\{i,j\}$ for two elements $i,j$ of $I$.
\item If $U(W)=\{x\}$, then $W=\mu x$ with $0<\mu<\kappa$. If $U(W)=\{i\}$ with $i\in I$ and $W=\mu i$,
then $\alpha_i\in\{\mu+1,\mu+2\}$; if $\alpha_i=\mu+2$, then $(F-p_i,d)$ is an entry of column $i$.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) We have $A-d\notin S$ because $U(A)=\{x\}$, and $A-d\notin P$ because $d\notin K_x$. If $A-d=F$, then
$F-p_a=a-d$ is in $P$, against Theorem~\ref{thm:unit}. So $A-d\notin\PF(S)$, and \eqref{eq:AS} gives
$W=F-(A-d)\in S$, with $W\neq0$. If $W-d=F-A\in S$, then $F\in S$. If $W-A\in S$, then
$W+i-j=(W-A)+(p_j+i)\in S$ for all $i,j\in I$. So $W+a$, $W+b$, $W+c$ all have support of size at least $3$, against
Lemma~\ref{lem:wide}(c) with $d$ in place of both $a$ and $b$.

(b) is Lemma~\ref{lem:wide}(c) in the same way. (c) follows from (b) and
$U(W+i)\supseteq U(W)\cup\{i\}$ for two values of $i$. (d) The first claim follows from (a). For the
second, $\mu<\alpha_i$. If $\mu+1<\alpha_i$, then $F-p_i+d=W+i=(\mu+1)i$ is pure, so it is $D_i$ by
Lemma~\ref{lem:pure}.
\end{proof}

\noindent\emph{Outline of the rest.} Four cases remain: $W=\mu x$; $W=\mu i$ with $\alpha_i=\mu+1$; $W=\mu i$ with
$\alpha_i=\mu+2$; and $U(W)=\{i,j\}$. In the second case $K_i\subseteq U(W+j)$ for all $j\in I$, and one
is led to six different generators in all subcases, by counting exclusive columns and empty columns.
In the other cases one studies which pairs of $I$ occur together in a factorization of $A+x$, and
which in one of $A+d$. No pair does so in both. This leaves one pair for each of $A+x$ and $A+d$, and the
three cases are closed by comparing the critical multiples of $a$, $b$ and $c$. \hfill$\diamond$

\section{Columns with at most two entries}\label{sec:two}
By Corollary~\ref{cor:three} and Theorem~\ref{thm:three}, in a large semigroup all columns have at
most two entries, so at most two colours occur in a column. This leaves only finitely many arrangements of
colours in columns. We collect what is needed to exclude them.

\begin{lemma}\label{lem:cap}
In a large semigroup the midpoint colour occurs in at most two columns.
\end{lemma}
\begin{proof}
Let $f=F/2\in P$, and let $(f,i_1),(f,i_2),(f,i_3)$ be entries of three different columns
$x_1,x_2,x_3$. For $r\ne s$, $f+i_r-i_s\in P$ would imply $f+i_r-i_s=f$ by
Theorem~\ref{thm:nocross}, which is false. So by \eqref{eq:tri} exactly one of $x_r=i_s$ and $x_s=i_r$
holds. There are three pairs $\{r,s\}$ and each $r$ accounts for at most one of them. So, up to order,
$x_1=i_2$, $x_2=i_3$, $x_3=i_1$. Writing $i,j,l$ for $i_1,i_2,i_3$,
\[
 f+i=m_1j,\qquad f+j=m_2l,\qquad f+l=m_3i .
\]
Let $h,h'$ be the other two generators. By \eqref{eq:tri} with $p=F-p=f$, at most one of
$h'\in U(f+h)$ and $h\in U(f+h')$ holds, so we may assume $h'\notin U(f+h)$. Also $h\notin U(f+h)$. So
$f+h=ui+vj+wl$ with $u,v,w\ge0$. If $u\ge m_3$, then $h-l=f+h-m_3i\in S$, which is impossible for
distinct minimal generators. So $u\le m_3-1$, and likewise $v\le m_1-1$ and $w\le m_2-1$. The sum of the
three displayed equations is $3f=(m_3-1)i+(m_1-1)j+(m_2-1)l$. Subtracting $f+h$ gives $F-h=2f-h\in S$,
so $F\in S$, a contradiction.
\end{proof}

\begin{theorem}[\textsf{Lean}]\label{thm:lone}
In a large semigroup in which all five columns are nonempty, it is impossible that the
midpoint colour occurs in exactly one column and that this column is exclusive.
\end{theorem}
\noindent\emph{Outline.} By Theorem~\ref{thm:unit}, $\alpha_z\ge3$ for every nonempty column $z$. Under
this condition one can list the possible supports of the five rows $f+i$, and there are six tables. An
analysis of each shows that there is a colour $\{r,F-r\}$ that occurs in each of the other four
columns. Since a third colour exists and has an exclusive column by Theorem~\ref{thm:own}, this is a
contradiction. \hfill$\diamond$

\begin{definition}
A colour is \emph{thin} if it occurs in exactly two columns and exactly one of them is exclusive for
it.
\end{definition}

\begin{theorem}[\textsf{Lean}, with certificates]\label{thm:twice}
In a large semigroup, every colour other than the midpoint occurs in at least two columns.
\end{theorem}
\begin{theorem}[\textsf{Lean}, with certificates]\label{thm:nn}
In a large semigroup there is at most one non-midpoint colour that is thin and shares a column with
another non-midpoint colour.
\end{theorem}
\begin{theorem}[\textsf{Lean}, with certificates]\label{thm:mn}
Let $S$ be large with $|P|=5$, and suppose that the midpoint colour is thin. Then no other
colour is thin.
\end{theorem}

We comment on these three theorems in Section~\ref{sec:cert}. Granting them, the almost symmetric
half of Theorem~\ref{thm:main} follows by listing the arrangements.

\begin{theorem}\label{thm:as}
There is no large semigroup. That is, an almost symmetric numerical semigroup with five minimal generators
has type at most five.
\end{theorem}
\begin{proof}
Let $S$ be large, let $n$ be the number of non-midpoint colours, and let $\delta\in\{0,1\}$ be the number
of midpoint colours. Then $|P|=2n+\delta\ge5$. Choose an exclusive column for each colour. This uses $n+\delta$
columns. In each of the other $5-n-\delta$ columns at most two colours occur. Each of the $n$ non-midpoint colours
occurs in one of them, by Theorem~\ref{thm:twice}. So $n\le2(5-n-\delta)$, that is $3n\le10-2\delta$. Hence
$n=2$ if $\delta=1$, and $n=3$ if $\delta=0$. In both cases exactly two columns remain. Let $M$
denote the midpoint colour and $a,b,c$ the others. We write $ab$ for a column in which $a$ and $b$ occur, and so on, and $-$ for
an empty column. Up to renaming $a,b,c$, the two remaining columns are as follows.
\begin{center}\small
\begin{tabular}{@{}lll@{}}\toprule
chosen exclusive columns & other two columns & excluded by\\\midrule
$M,a,b$ & $\{ab,-\}$, $\{ab,M\}$ & Theorem~\ref{thm:nn} for $a,b$\\
$M,a,b$ & $\{ab,Ma\}$ & Theorem~\ref{thm:mn} for $b$\\
$M,a,b$ & $\{Ma,b\}$ & Theorem~\ref{thm:mn} for $a$\\
$M,a,b$ & $\{Ma,Mb\}$ & Lemma~\ref{lem:cap}\\
$M,a,b$ & $\{ab,a\}$, $\{ab,ab\}$, $\{a,b\}$ & Theorem~\ref{thm:lone}\\
$a,b,c$ & $\{ab,c\}$ & Theorem~\ref{thm:nn} for $a,b$\\
$a,b,c$ & $\{ab,ac\}$ & Theorem~\ref{thm:nn} for $b,c$\\\bottomrule
\end{tabular}
\end{center}
The list is complete, because each of $a,b$ (and $c$, if $\delta=0$) has to occur in the last two
columns and each column holds at most two colours. In the rows that cite Theorem~\ref{thm:nn} or~\ref{thm:mn} the colours named are thin, and in those that cite Theorem~\ref{thm:mn} the midpoint is thin as well. In every row the
hypotheses of the cited result hold. So all ten arrangements are impossible.
\end{proof}

\subsection{The certificates}\label{sec:cert}
We explain how statements about arbitrary semigroups are reduced to a finite computation, and what
exactly is computed.

Fix a colour $\{p,q\}$ with $q=F-p$, and suppose that it violates Theorem~\ref{thm:twice}, or that it is thin. By
Theorem~\ref{thm:identity} its ten rows have total surplus at most $2$, so all but few of their
supports have size two, and \eqref{eq:tri} relates the supports of $p+i$ and $q+j$. So there is a
finite list of possible tables of the ten supports $U(p+i),U(q+i)$. For each table, choose for every
row at most three factorizations that together show the whole support. There are finitely
many patterns telling which generators occur in which chosen factorization. The coefficients
remain unknown positive integers of arbitrary size.

A contradiction for one pattern is derived from two kinds of facts. First, bounds: for instance, a
row whose support does not contain a certain set has fewer than $\alpha_x$ copies of $x$. Second,
\emph{reflections}: an integral combination of the ten equations whose value is, say, $p+i$, whose
coefficients at all generators but one are known to be nonnegative, and that would use a generator
outside $U(p+i)$ if the last coefficient were nonnegative too. So that coefficient is negative, which is a
new inequality between two unknowns. A certificate is a list of such steps
that ends with a contradiction. It contains no numerical bounds and proves the claim for all
semigroups of the given pattern. The computations of Appendix~\ref{app:own} are of the same nature,
and give a good impression of a single certificate.

In Lean, the checker that reads a certificate is a function that is proved to be sound, and the
completeness of the lists of tables and patterns is also proved. The numbers are as follows.
\begin{itemize}
\item \emph{Theorem~\ref{thm:twice}.} If a colour occurs in only one column, there are $104$ tables
with $4{,}304$ patterns. Of these, $4{,}271$ are excluded by certificates in which no case
distinction is needed. The other $33$ are treated by hand, and each of them leads to a contradiction or to an empty column. So there is an empty column. A second colour
occurring in only one column is then excluded by $4{,}563$ certificates for pairs of colours, and by $10{,}179$
if one of them is the midpoint. In the last remaining arrangement the two
other colours contradict Theorem~\ref{thm:nn} or Theorem~\ref{thm:mn}. The proofs of these two theorems do not use Theorem~\ref{thm:twice}, so there is no circularity.
\item \emph{Theorem~\ref{thm:nn}.} For a single thin colour, $26{,}997$ certificates, grouped in $648$ modules,
leave $33$ families of patterns. Two thin colours are excluded by $3{,}250$ certificates for pairs of such patterns.
\item \emph{Theorem~\ref{thm:mn}.} For the midpoint there are $45$ tables with $498$ patterns, of which
$464$ are excluded directly. The pairs with a second thin colour need $4{,}374$ certificates.
\end{itemize}
These counts describe one particular proof, and we made no attempt to minimize them.

\section{Semigroups that are not almost symmetric}\label{sec:nas}
Now let $S$ be nearly Gorenstein but not almost symmetric, with $|G|=5$. We assume $t(S)\ge5$ and
look for a contradiction. In this section $K$ denotes an integer, not the canonical ideal. We call $K\in\ZZ$ \emph{admissible} if $K-f\in S$ for all $f\in\PF(S)$. So
$S$ is nearly Gorenstein if and only if for each $h\in G$ there is $\eta\in\PF(S)$ such that
$h+\eta$ is admissible. We call such an $\eta$ a \emph{label} of $h$.

\subsection{The element \texorpdfstring{$K$}{K}}
\begin{lemma}\label{lem:K}
There are $c<k$ in $G$ and $g\in P$ such that $K:=F+c=g+k$ is admissible and $F+k$ is not.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:asng} there is a generator $h$ for which $F+h$ is not admissible. Let $k$ be the
smallest one, and let $g$ be a label of $k$. Then $g\ne F$. Put $K=g+k$. Then $K-F\in S$, and $K\ne F$ since
$K\in S$. So $K-F=c+s$ with $c\in G$ and $s\in S$. From $g<F$ we get $c<k$, so $F+c$ is
admissible by the choice of $k$, and $F+c-g\in S\setminus\{0\}$. Now $k=s+(F+c-g)$ and $k$ is a
minimal generator, so $s=0$.
\end{proof}

\begin{lemma}\label{lem:collision}
Let $K'$ be admissible, and suppose that $K'-z\in\PF(S)$ for three different $z\in G$. Then
$t(S)\le4$.
\end{lemma}
\begin{proof}
Let $z_1,z_2,z_3$ be these generators and $u,v$ the other two. Note that $K'\in S$. Let
$f\in\PF(S)$ be different from all $K'-z_r$, and let $X_f=K'-f\in S\setminus\{0\}$. If $X_f$ used
$z_r$, then $(K'-z_r)-f\in S$, against Lemma~\ref{lem:basic}(a). So $X_f$ uses only $u$ and $v$.
Suppose that $X_f$ uses $u$. Then $f+u$ does not use $u$. It does not use $z_r$ either, since otherwise
$K'-z_r=(X_f-u)+(f+u-z_r)\in S$. So $f+u$ is a multiple of $v$. If this happens for $f$ and $f'$, then
$f-f'$ is a multiple of $v$, so $f=f'$. In the same way there is at most one $f$ such that $X_f$ uses
$v$. We show that there are no two different such elements. Suppose that $X_f$ uses only $u$ and $X_{f'}$ uses only $v$. Then $X_{f'}=mv$ and
$f+u=rv$. If $m\le r$, then $f'=(X_f-u)+(r-m)v\in S$, because
$X_f-u+f+u-X_{f'}=f'$. If $m>r$, then $X_{f'}-u=(m-r-1)v+(f+v)\in S$, so $X_{f'}$ uses $u$. Both are
impossible.
\end{proof}

Fix $c,k,g,K$ as in Lemma~\ref{lem:K}. Since $K-c=F$, $K-k=g$ and $t(S)\ge5$, Lemma~\ref{lem:collision} shows
\begin{equation}\label{eq:exact}
 K-z\notin\PF(S)\quad\text{for the other three generators }z .
\end{equation}
These three are called \emph{residual}. Put $\ext=\PF(S)\setminus\{F,g\}$. We must show
$|\ext|\le2$. For $p\in\ext$ let $X_p=K-p\in S\setminus\{0\}$.

\begin{lemma}\label{lem:packet}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $K$ uses exactly the residual generators.
\item For $p\in\ext$, $X_p$ uses neither $c$ nor $k$ and is not a generator. If $X_p$ uses $r$, then
$p+r$ uses none of $c,k,r$.
\item If $\eta\in\PF(S)$ is a common label of all residual generators, then $\eta\in\{F,g\}$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) We have $K-c=F$ and $K-k=g$, and these are not in $S$. Let $z$ be residual and suppose $K-z\notin S$. By
Lemma~\ref{lem:basic}(c) there is $f\in\PF(S)$ with $f-K+z\in S$. Then $z=(K-f)+(f-K+z)$ with
$K-f\in S\setminus\{0\}$, so $f=K-z$, against \eqref{eq:exact}.

(b) $X_p-c=F-p$ and $X_p-k=g-p$ are not in $S$. If $X_p$ were a generator $z$, then $K-z=p$, so
$z\in\{c,k\}$ by \eqref{eq:exact}, and $p\in\{F,g\}$. Let $r\in U(X_p)$. If $p+r$ uses
$z\in\{c,k\}$, then $K-z=(X_p-r)+(p+r-z)\in S$, which is false. Clearly $p+r$ does not use $r$.

(c) Suppose $\eta\in\ext$ and let $r\in U(X_\eta)$. Then $r$ is residual, and $r+\eta-F\in S$ since $\eta$ is a label of
$r$. Hence $c=K-F=(X_\eta-r)+(r+\eta-F)$. The first summand is not zero by (b), so
$\eta+r=F\in S$, a contradiction.
\end{proof}

There are two cases. In the \emph{aligned} case the residual generators have a common label, and in the
\emph{exchange} case they do not.

\subsection{The aligned case: a grading}\label{sec:aligned}
Let $\eta$ be a common label. By Lemma~\ref{lem:packet} we can write $\{F,g\}=\{\eta,\theta\}$ and
\begin{equation}\label{eq:mn}
 K=n+\eta=m+\theta,\qquad\text{with }(n,m)=(c,k)\text{ if }\eta=F,\quad (n,m)=(k,c)\text{ if }\eta=g .
\end{equation}
Then $\eta-\theta=m-n$, and for each residual $r$
\begin{equation}\label{eq:res}
 r+m-n=r+\eta-\theta\in S .
\end{equation}

\begin{lemma}\label{lem:reflect}
If $p\in\ext$, then $\eta-p\in\ext$ and $\eta-p+m\in S$.
\end{lemma}
\begin{proof}
Let $r\in U(X_p)$. Then $\eta-p+m=(X_p-r)+(r+m-n)\in S$, using \eqref{eq:res} and $X_p=n+\eta-p$. Also
$\eta-p+n=X_p\in S$, and $\eta-p+r'\in S$ for each residual $r'$ because $\eta$ is a label. Since $\eta-p\notin S$,
it is in $\PF(S)$. It is not $\eta$. Suppose $\eta-p=\theta$. Then $p=m-n>0$, so $\eta=F$ and
$p=k-c$. As $F+k$ is not admissible, there is $f\in\PF(S)$ with $F+k-f\notin S$. Clearly
$f\ne F$, and $f\notin\ext$ by what we have shown. So $f=g$, and
$F+k-g=2k-c=p+k\in S$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:chain}
There is an integer $L\ge2$ such that $K+n=(L+1)m$ and, for $s\in S$,
\begin{equation}\label{eq:chain}
 s+m-n\notin S\iff s\in\{0,m,2m,\dots,(L-1)m\}.
\end{equation}
\end{lemma}
\begin{proof}
Let $s\in S$ with $s+m-n\notin S$, and choose $f\in\PF(S)$ with $e:=f-(s+m-n)\in S$. We claim that $f=\theta$. If
$f=\eta$, then $\theta=e+s\in S$, which is false. If $f\in\ext$, let $f'=\eta-f\in\ext$. Then
$X_{f'}=f+n=e+s+m$ uses $m$, against Lemma~\ref{lem:packet}(b). So $f=\theta$. Put
$T=\theta+n-m$. We have shown that $s+m-n\notin S$ implies $T-s\in S$. The converse holds since
$(T-s)+(s+m-n)=\theta$.

If $\eta=g$, then $m-n<0$. If $\eta=F$, then $m-n=k-c\notin S$ because $k$ is a minimal generator. So
we may take $s=0$ above, and $T\in S$. If $T$ used a generator $z\ne m$, then $z+m-n\notin S$. But
$n+m-n=m\in S$, and for residual $z$ we have \eqref{eq:res}. So $T=(L-1)m$ with $L\ge1$, and its
divisors in $S$ are $0,m,\dots,(L-1)m$. This gives \eqref{eq:chain}, and
$K+n=\theta+m+n=(L+1)m$. Finally suppose $L=1$, so that $\theta+n=m$. If $\eta=g$, this says $F+k=c$, which is
absurd. If $\eta=F$, then $2k-c\in S$ by \eqref{eq:chain}. Lemma~\ref{lem:reflect} gives $F+k-f\in S$
for $f\in\ext$, and $F+k-g=2k-c\in S$. So $F+k$ is admissible, a contradiction.
\end{proof}

Let $\Ap(S,n)=\{w\in S:w-n\notin S\}$, which contains exactly one element of each residue class modulo
$n$, namely the smallest element of $S$ in it. Let $\Pi$ be the set of all $w\in\Ap(S,n)$ that do not use $m$. If $w\in\Pi$ and $w-s\in S$ with $s\in S$, then
$s\in\Pi$.

\begin{lemma}\label{lem:ap}
Let $\Delta=\{s\in S:K-s\in S\}$ and $X=\{p+n:p\in\ext\}$. Then
\[
 \Ap(S,n)=\Pi\sqcup\{m,2m,\dots,Lm\},\qquad \Pi=\Delta\sqcup X .
\]
Every $w\in X$ is maximal in $\Pi$: we have $w+s\notin\Pi$ for all $s\in S\setminus\{0\}$.
\end{lemma}
\begin{proof}
The elements of $\Delta$ use neither $n$ nor $m$, by Lemma~\ref{lem:packet}(a), so $\Delta\subseteq\Pi$. By
Lemma~\ref{lem:reflect}, $p+n=X_{\eta-p}$ does not use $m$, and $p\notin S$. So $X\subseteq\Pi$. Since
$K-(p+n)=\eta-p\notin S$, the sets $\Delta$ and $X$ are disjoint. By \eqref{eq:chain}, $jm-n\notin S$
for $1\le j\le L$.

Let $w\in\Ap(S,n)$, and choose $f\in\PF(S)$ with $e=f-w+n\in S$. If $f=\eta$, then $K-w=e\in S$ and
$w\in\Delta$. If $f\in\ext$ and $e=0$, then $w\in X$. If $f\in\ext$ and $e\ne0$, then
$K-w=e+(\eta-f)\in S$, and $w\in\Delta$. If $f=\theta$, then $K-w=e+m-n$. This is in $S$, unless $e=jm$ with
$0\le j\le L-1$, by \eqref{eq:chain}. In the latter case $w=\theta+n-jm=(L-j)m$.

If $w\in X$ and $w+s\in\Pi$ with $s\ne0$, then $w+s\in\Delta$ would imply $w\in\Delta$, and
$w+s=p'+n\in X$ with $w=p+n$ would give $p'-p=s\in S$. Both are false.
\end{proof}

\begin{proposition}\label{prop:grading}
We have $\gcd(m,n)=1$. Let $N=n-L-1$. The set $\Pi$ has exactly $N+1$ elements $b(0),\dots,b(N)$, and
they can be written as
\begin{equation}\label{eq:b}
 b(t)=t(n-m)+nJ(t),\qquad J(0)=0,\qquad J(t)\in\ZZ\qquad(0\le t\le N).
\end{equation}
Moreover $K=b(N)$, and the \emph{degree} $t$ is additive: if $b(s)+b(t)=b(u)$, then $u=s+t$.
\end{proposition}
\begin{proof}
\emph{Consequences of $\gcd(m,n)=1$.} Assume this first. Then the elements of $\Ap(S,n)$ are determined by
the unique $t\in\{0,\dots,n-1\}$ with $w\equiv-tm\pmod n$. The elements $m,\dots,Lm$ have
$t=n-1,\dots,n-L$, so those of $\Pi$ have $t=0,\dots,N$. This is \eqref{eq:b}. As $K+n=(L+1)m$,
the element $K\in\Pi$ has $t=N$.

\emph{Case $\eta=g$.} Here $m=c<k=n$. By \eqref{eq:chain} we can subtract $n-m$ from any element of $S$
until we arrive at a multiple of $m$. So every element of $S$ is of the form $jm+i(n-m)$ with
$i,j\ge0$. As $S$ contains consecutive integers, $\gcd(m,n)=1$. If $1\le t\le N$, then
$b(t)-(n-m)\in S$ is in the class of $b(t-1)$. So $b(t-1)\le b(t)-(n-m)$, that is, $J(t-1)\le J(t)$, and in particular $J\ge0$. Now let
$b(s)+b(t)=b(u)$. Then $u\equiv s+t\pmod n$ and $s+t<2n$. If $s+t\ge n$, then $u=s+t-n<s$, and comparing \eqref{eq:b} gives
$J(u)=J(s)+J(t)+(n-m)>J(s)$, against monotonicity. So $u=s+t$.

\emph{Case $\eta=F$.} Here $n=c<k=m$. Put $e=k-c>0$. We first show that
\begin{equation}\label{eq:me}
 je\notin S\qquad(1\le j\le L+1).
\end{equation}
If $j\le L$, then $je+(j-1)c=(j-1)k+e\notin S$ by \eqref{eq:chain}. For $j=L+1$ we have
$(L+1)e=K+c-(L+1)c=F-(L-1)c\notin S$.

For residual $a$ we have $a+e\in S$ by \eqref{eq:res}. Write $a\to b$ if $b\in U(a+e)$.
\begin{equation}\label{eq:arrow}
 \parbox{.8\linewidth}{\centering If $a$ is residual, then $a+e$ uses neither $k$ nor $a$, and $\to$ has no cycle on the
 residual generators.}
\end{equation}
Indeed $a+e-k=a-c\notin S$ and $a+e-a=e\notin S$. Suppose $a_1\to a_2\to\dots\to a_j\to a_1$ is a cycle with
distinct $a_i$. Then $2\le j\le3$, and summing $a_i+e-a_{i+1}\in S$ over the cycle gives
$je\in S$. This contradicts \eqref{eq:me} because $j\le3\le L+1$.

Suppose that $d=\gcd(k,c)>1$. Not all generators are divisible by $d$, so some residual generator is not. If $a$ is
residual and $d\nmid a$, then $d\nmid a+e$, and a factorization of $a+e$ contains a generator $b$ with $d\nmid b$. This $b$
is residual and $a\to b$. So we can continue forever, and there is a cycle. Hence $\gcd(k,c)=1$.

It remains to prove additivity. For this we use the Ap\'ery set with respect to $k$. For
$0\le t\le k-1$ let $v_t=tc-h(t)k$ be the element of $\Ap(S,k)$ congruent to $tc$. For $t\ge1$ we have
$v_{t-1}+c\in S$, and $v_t+e\in S$ by \eqref{eq:chain}, as $v_t$ is not a multiple of $k$. These two elements are
congruent to $v_t$ and $v_{t-1}$ respectively, and comparing sizes gives
$h(t-1)\le h(t)\le h(t-1)+1$. Clearly $h(0)=0$. Since $K-k=g\notin S$ and $K=(L+1)k-c\equiv(k-1)c$, we have
$K=v_{k-1}$ and $h(k-1)=c-L-1$. As $K-c=F\notin S$, we have $v_{k-2}\ne K-c$, so $h(k-2)=c-L-2$.

If $w\in\Pi$, then $w$ does not use $k$, so $w=v_t$ for some $t$. As
$v_t=h(t)(c-k)+(t-h(t))c$ and $0\le h(t)\le N$, the degree of $w$ in the sense of \eqref{eq:b} is
$h(t)$. We call $t$ the \emph{position} of $w$. If $t\ge1$, then $v_t-c\notin S$ and so
$h(t-1)=h(t)-1$. The residual generators belong to $\Pi$, since they do not use $k$ and $a-c\notin S$. For a residual generator $a=v_x$ this gives
\begin{equation}\label{eq:prev}
 a+e=(x-1)c-(h(x)-1)k=v_{x-1}.
\end{equation}

By \eqref{eq:arrow} we can number the residual generators $a_1,a_2,a_3$ in such a way that $a_i\to a_j$ implies $j<i$. Let $x_i$ be
the position of $a_i$ and $H_i=h(x_i)$. For $0\le\ell\le3$ and $t\ge0$ let
\[
 Q_\ell(t)=\max\Bigl\{\sum_{i\le\ell}n_iH_i:\ n_i\ge0,\ \sum_{i\le\ell}n_ix_i\le t\Bigr\}.
\]
If $t\le k-1$, then $Q_\ell(t)\le h(t)$, because
$\sum n_ia_i+(t-\sum n_ix_i)c=tc-(\sum n_iH_i)k$ is an element of $S$ congruent to $v_t$. We prove by induction on $\ell$:
\begin{gather}
 Q_{i-1}(x_i-1)\ge H_i-1\quad\text{for }1\le i\le\ell,\label{eq:refine}\\
 Q_\ell(t+jk)<Q_\ell(t)+jc\quad\text{for }0\le t\le k-1,\ j\ge1.\label{eq:nowrap}
\end{gather}
Suppose both hold for $\ell-1$ (for $\ell-1=0$, \eqref{eq:nowrap} is trivial). By
\eqref{eq:prev} and the choice of the numbering, $v_{x_\ell-1}=a_\ell+e$ is a sum of $c$'s and of $a_i$ with $i<\ell$. Let $n_i$ be
the multiplicity of $a_i$, and let $T$ be the number of $c$'s plus $\sum n_ix_i$. Comparing with $v_{x_\ell-1}$ and
using $\gcd(c,k)=1$ we get $T=x_\ell-1+jk$ and $\sum n_iH_i=H_\ell-1+jc$ for some $j\in\ZZ$. Here $j\ge0$, since
$T\ge0$ and $x_\ell-1<k$. By \eqref{eq:nowrap} for $\ell-1$ and
$Q_{\ell-1}(x_\ell-1)\le h(x_\ell-1)=H_\ell-1$ we have $j=0$. This is \eqref{eq:refine} for
$i=\ell$. Then \eqref{eq:nowrap} for $\ell$ follows from Lemma~\ref{lem:cut} below with
$\alpha=t+(j-1)k$ and $\beta=k-2$:
\[
 Q_\ell(t+jk)\le Q_\ell(t+(j-1)k)+Q_\ell(k-2)+\max(\ell,2)\le Q_\ell(t+(j-1)k)+(c-L-2)+(L+1),
\]
and induction on $j$.

Finally let $w=v_t\in\Pi$ and let $w=\sum n_ia_i$ be any factorization. As before,
$\sum n_ix_i=t+jk$ and $\sum n_iH_i=h(t)+jc$ with $j\ge0$, and \eqref{eq:nowrap} with $Q_3(t)\le h(t)$ gives $j=0$. So
the degree of $w$ is $\sum n_iH_i$ for every factorization of $w$. This implies additivity.
\end{proof}

\begin{lemma}\label{lem:cut}
Let $\ell\ge1$, and let $x_i\ge1$ and $H_i\ge0$ be integers satisfying \eqref{eq:refine}. Then
$Q_\ell(\alpha+\beta+2)\le Q_\ell(\alpha)+Q_\ell(\beta)+\max(\ell,2)$ for all integers $\alpha,\beta\ge0$.
\end{lemma}
\begin{proof}
Write $Q=Q_\ell$. Call $i$ the type of an item of length $x_i$ and value $H_i$. We also allow items of length $1$ and value
$0$, called blanks and considered to be of type $0$. By \eqref{eq:refine} an item of type $i\geq 1$ may be replaced, without loss
of value, by a \emph{unit} of length $1$ and value $1$ and a collection of items of types less than $i$ and total length
$x_i-1$. We claim: for $\delta\in\{0,1,2\}$, a collection of items of types at most $\ell'\le\ell$ and total
length $\alpha+\beta+\delta$ has value at most $Q(\alpha)+Q(\beta)+\rho$, where $\rho=\ell'$
if $\delta\le1$ and $\rho=\max(\ell',2)$ if $\delta=2$. The case $\delta=2$, $\ell'=\ell$ is the
lemma. We use induction on $\ell'$, the case $\ell'=0$ being trivial. Put the items side by side on the
interval $[0,\alpha+\beta+\delta]$.

$\delta=0$. If the point $\alpha$ is the end of an item, we are done. Otherwise it is
inside an item of type $i\ge1$, which extends by $\alpha'\ge1$ to the left and by $\beta'\ge1$ to the right of it. Replace the
item by a unit and a collection of length $(\alpha'-1)+\beta'$. By induction the latter has value at most
$Q(\alpha'-1)+Q(\beta')+i-1$. Together with the items to the left and to the right, and since $Q$ is
superadditive and monotone, we get at most $Q(\alpha-1)+Q(\beta)+1+(i-1)$.

$\delta=1$. If $[\alpha,\alpha+1]$ is a blank, remove it. Otherwise it is covered by an item of
type $i\ge1$. Replace this item by a unit, placed on $[\alpha,\alpha+1]$, and a collection to which the case $\delta=0$ applies. The value is at
most $Q(\alpha)+Q(\beta)+1+(i-1)$.

$\delta=2$. If $[\alpha,\alpha+2]$ is covered by one item of type $i$, replace it by a unit and a
collection to which the case $\delta=1$ applies. Otherwise one item ends at $\alpha+1$ and the next one
begins there. Replace each of them that is not a blank by a unit next to the point $\alpha+1$ and a collection. The
two units have value at most $2$, and the rest fits into the intervals of lengths $\alpha$ and $\beta$.
\end{proof}

\subsection{The aligned case: a knapsack function}
Both cases $\eta=F$ and $\eta=g$ now have the same form. If $\ext=\emptyset$ there is nothing to prove, so let $\ext\ne\emptyset$. The residual generators belong to
$\Pi$: they do not use $m$, and $a-n\notin S$. As $\Pi\setminus\{0\}$ contains $K\neq 0$, we have $N\ge1$. By
additivity $b(1)$ is a generator. So the residual generators are $b(1),b(r),b(s)$ with $1<r<s\le N$. If
$n_1+n_2r+n_3s=t\le N$, then $n_1b(1)+n_2b(r)+n_3b(s)$ is an element of $S$ in the class of $b(t)$, so
it is at least $b(t)$. For at least one choice of the $n_i$ we have equality, because $b(t)$ has a
factorization and the degree is additive. Hence
\[
 J(t)=\min\{n_1J(1)+n_2J(r)+n_3J(s):\ n_1+n_2r+n_3s=t\}.
\]
Put $\beta=rJ(1)-J(r)$ and $\gamma=sJ(1)-J(s)$. These are positive because $b(r)$ and $b(s)$ are
generators, hence different from the multiples $rb(1)$ and $sb(1)$ in the same classes. So
\begin{equation}\label{eq:Gdef}
 J(t)=tJ(1)-\Phi(t),\qquad \Phi(t)=\max\{j\beta+l\gamma:\ j,l\ge0,\ jr+ls\le t\}\qquad(0\le t\le N).
\end{equation}

Let $p\in\ext$, let $x$ be the degree of $p+n$, and let $y$ be the degree of $\eta-p+n$. The sum of these two
elements is $K+n$. So $x+y\equiv N\pmod n$, and $x+y\le2N<N+n$ gives $y=N-x$. By \eqref{eq:b} we have
$J(x)+J(y)=J(N)+1$, that is
\begin{equation}\label{eq:defect}
 \Phi(N)=\Phi(x)+\Phi(N-x)+1 .
\end{equation}
By Lemma~\ref{lem:ap}, $p+n$ is maximal in $\Pi$. So for each residual generator $b(d)$ with $x+d\le N$ we have
$b(x)+b(d)\ne b(x+d)$, hence $J(x+d)<J(x)+J(d)$. In terms of $\Phi$ this says
\begin{equation}\label{eq:max}
 \Phi(x+1)>\Phi(x),\qquad \Phi(x+r)>\Phi(x)+\beta,\qquad \Phi(x+s)>\Phi(x)+\gamma,
\end{equation}
where each inequality is required only if the argument on the left is at most $N$. The same holds for $N-x$.

\begin{lemma}\label{lem:knap}
Let $1<r<s\leq N$ and $\beta,\gamma>0$ be integers, and let $\Phi$ be as in \eqref{eq:Gdef}. Let $\mathcal X$ be a set of integers
in $[0,N]$ such that every $x\in\mathcal X$ satisfies \eqref{eq:defect} and \eqref{eq:max}, and
$N-x\in\mathcal X$. Then $\mathcal X\subseteq\{x,N-x\}$ for some $x$.
\end{lemma}
\begin{proof}
A pair $(j,l)$ attaining the maximum in $\Phi(t)$ is called a solution at $t$. We use the following
remark: if $x$ satisfies \eqref{eq:max} and $x+r\le N$, then no solution at $x+r$ has $j>0$. Otherwise, lowering $j$ by one
gives $\Phi(x)\ge \Phi(x+r)-\beta$. In the same way, if $x+s\le N$, no solution at $x+s$ has $l>0$. Let $x\in\mathcal X$, $y=N-x$ and $x\le y$.

(1) \emph{If $x<r$, then $x=r-1$.} Here $\Phi(x)=0$. If $x=N$ then $y=0=x$, which contradicts \eqref{eq:defect}. So $x+1\le N$, and
$\Phi(x+1)>0$ gives $x+1\ge r$.

(2) \emph{If $x\ge r$, then $y<s$.} Assume $y\ge s$. If $x\ge s$, take a solution at $x+r$ and one at $y+s$. Both arguments are at most $N$. By
the remark the first consists of items $s$ only and the second of items $r$ only, and both are nonempty since their values are
positive. Remove one item $s$ from the first and one item $r$ from the second, and take the union. The length is at most
$(x+r-s)+(y+s-r)=N$. By \eqref{eq:max} the value is at least
$(\Phi(x)+\beta+1-\gamma)+(\Phi(y)+\gamma+1-\beta)=\Phi(N)+1$, a contradiction. If $x<s\le y$, the same
argument applies to $x+s\le N$ and $y+r\le N$.

(3) \emph{If $x\ge r$, then $x=y$.} Suppose $r\le x<y<s$. Put $q=\lfloor x/r\rfloor$ and $q'=\lfloor y/r\rfloor$, so
$\Phi(x)=q\beta$ and $\Phi(y)=q'\beta$. As $x+1\le y<s$, $\Phi(x+1)>\Phi(x)$ implies $r\mid x+1$. So $q'\ge q+1$. Since $x+r$ and $y+r$ are at most
$N<2s$, the remark shows that the solutions there consist of a single item $s$. Hence $s\le x+r$ and
$\gamma\ge \Phi(y)+\beta+1=(q'+1)\beta+1$. Now $N-s\ge y-r$, so one item $s$ and $q'-1$ items $r$ fit into $N$, and
\[
 \Phi(N)\ge(q'+1)\beta+1+(q'-1)\beta=2q'\beta+1>(q+q')\beta+1=\Phi(N),
\]
a contradiction.

(4) \emph{If $x=y=N/2\ge r$, then $r-1\notin\mathcal X$.} By (2) we have $x<s$. Let $q=\lfloor x/r\rfloor\geq 1$. Then $\Phi(x)=q\beta$ and
$\Phi(N)=2q\beta+1$. As in (3), $s\le x+r$ and $\gamma\ge(q+1)\beta+1$. As $N-s\ge x-r$, one item $s$ and
$q-1$ items $r$ fit into $N$. So $\gamma+(q-1)\beta\le2q\beta+1$. Hence $\gamma=(q+1)\beta+1$, and $q$ items $r$ do not fit together with $s$, so
$N-s<qr$. We claim that $qr+s\le N+1$. By \eqref{eq:max}, $\Phi(x+1)>\Phi(x)$, so $s=x+1$ or $r\mid x+1$. If $s=x+1$, the claim
follows from $qr\le x$. Otherwise $s>x+1$ and $x=qr+r-1$. From $N-s<qr$ we get $s>2x-qr=x+r-1$, so $s=x+r$ and $qr+s=2x+1=N+1$. This proves the claim. It says that
one item $s$ and $q-1$ items $r$ fit into $N-r+1$. So $\Phi(N-(r-1))+\Phi(r-1)\ge \Phi(N)$, and $r-1$ does not
satisfy \eqref{eq:defect}.

By (1)--(3) the elements of $\mathcal X$ that are at most $N/2$ are among $r-1$ and $N/2$, and by (4) not
both occur if they are different.
\end{proof}

\begin{theorem}\label{thm:aligned}
In the aligned case $t(S)\le4$.
\end{theorem}
\begin{proof}
The degrees of the elements $p+n$, $p\in\ext$, form a set $\mathcal X$ as in Lemma~\ref{lem:knap}, and different
$p$ have different degrees. So $|\ext|\le2$.
\end{proof}

\subsection{The exchange case}\label{sec:exchange}
We call a pair $a\ne b$ in $G$ \emph{rigid} if $a+b$ has only the obvious factorization.

\begin{lemma}\label{lem:rigid}
If all three pairs of residual generators are rigid, then the residual generators have a common label.
\end{lemma}
\begin{proof}
Let $a,b$ be residual generators with labels $\eta_a\ne\eta_b$. Then $a+\eta_a-\eta_b$ and $b+\eta_b-\eta_a$ are in $S$ and have sum
$a+b$. Neither is zero, since $a+\eta_a\in S$ and $\eta_b\notin S$. By rigidity they are $a$ and $b$ in
some order, and since $\eta_a\ne\eta_b$ we get $a+\eta_a-\eta_b=b$, that is, $a+\eta_a=b+\eta_b$. Choose one label for each residual generator. If the three
labels are not all equal, there are two possibilities. If they are pairwise different, then the three values $a+\eta_a$
coincide in an admissible $K'$ with $K'-a=\eta_a\in\PF(S)$ for three $a$, and $t(S)\le4$ by
Lemma~\ref{lem:collision}, against our assumption. If $\eta_a=\eta_b\ne\eta_d$, then
$a+\eta_a=d+\eta_d=b+\eta_b$ and $a=b$, a contradiction.
\end{proof}

So in the exchange case at least one residual pair is not rigid. This is the opposite of what most
configurations force.

\begin{lemma}\label{lem:face}
Let $\{a,b,d\}$ be the residual generators. If for some $p\in\ext$ we have $X_p=ia+jb$ with
$i,j\ge1$, and $X_p$ does not use $d$, then $\{a,b\}$ is rigid.
\end{lemma}
\begin{proof}
$X_p-(a+b)\in S$, so every generator used by $a+b$ is used by $X_p$. By Lemma~\ref{lem:packet}(b) and
the hypothesis, $a+b$ uses only $a$ and $b$. A factorization $a+b=i'a+j'b$ other than the obvious one
has $i'=0$ or $j'=0$, and then $a$ is a multiple of $b$ or conversely.
\end{proof}

\begin{theorem}[\textsf{Lean}]\label{thm:exchange}
In the exchange case $t(S)\le4$.
\end{theorem}
\noindent\emph{Outline.} Assume $t(S)\ge5$, so there are three different elements in $\ext$. Let $H=\langle a,b,d\rangle$ be generated by the
residual generators. By Lemma~\ref{lem:packet} the elements $X_p$ and $K$ have all their factorizations in $H$, and if $X_p$ uses
$r$, then $p+r\in H$. Suppose first that each of the three critical relations of $a,b,d$ involves both of the
other generators. Herzog's theorem \cite{Herzog} describes all relations in $H$, and the elements $p$
for which $X_p$ uses $a$ and $b$ lie on one of two explicit lines, at most one on each. According to whether $X_p$ uses one, two or three
of the generators, one gets a short list of configurations for the three elements of $\ext$. In each of them
the possible factorizations of $K$ differ by multiples of a single relation, and one deduces that all
three pairs are rigid, or that a coefficient has the wrong sign. In the other case, after renaming, the critical multiples of $a$ and $b$ coincide. Then every element of the group generated by
$H$ has a unique normal form $ia+jb+ld$ with $i$ and $l$ bounded, and it is in $H$ if and only if
$j\ge0$. In these coordinates there are four places for elements of $\ext$, each of which holds at most one. For each of the four choices of
three places, all three pairs are rigid. This contradicts Lemma~\ref{lem:rigid}. \hfill$\diamond$

\begin{proof}[Proof of Theorem~\ref{thm:main}]
If $S$ is almost symmetric, use Theorem~\ref{thm:as}. Otherwise suppose $t(S)\ge5$ and define $c,k,g$
by Lemma~\ref{lem:K}. Theorems~\ref{thm:aligned} and~\ref{thm:exchange} give a contradiction.
\end{proof}

\section{The formal proof}\label{sec:lean}
The theorem is formalized in Lean~4 \cite{Lean}, version 4.19.0. The development uses only the
standard library distributed with Lean and not Mathlib. The final statement is written with the
definitions of the literature and is independent of the internal definitions of the
development. We reproduce it here, omitting namespaces and comments.
\begingroup\small
\begin{verbatim}
structure NumSemigroup where
  mem : Nat → Prop
  zero : mem 0
  add : ∀ {a b}, mem a → mem b → mem (a+b)
  cofinite : ∃ N, ∀ n, N ≤ n → mem n

def Mem (x : Int) : Prop := 0 ≤ x ∧ S.mem x.toNat
def Generates (G : List Nat) : Prop := ∀ n, S.mem n ↔ Span (· ∈ G) n
def MinimalGenerators (G : List Nat) : Prop :=
  S.Generates G ∧ ∀ g ∈ G, ¬ Span (fun x => x ∈ G ∧ x ≠ g) g
def EmbDim (e : Nat) : Prop :=
  ∃ G : List Nat, G.Nodup ∧ G.length = e ∧ S.MinimalGenerators G
def Frob (F : Int) : Prop := ¬ S.Mem F ∧ ∀ x, F < x → S.Mem x
def PF (f : Int) : Prop := ¬ S.Mem f ∧ ∀ s, S.Mem s → s ≠ 0 → S.Mem (f+s)
def HasType (t : Nat) : Prop :=
  ∃ L : List Int, L.Nodup ∧ L.length = t ∧ ∀ f, f ∈ L ↔ S.PF f
def K (z : Int) : Prop := ∃ F, S.Frob F ∧ ¬ S.Mem (F-z)
def M (z : Int) : Prop := S.Mem z ∧ z ≠ 0
def Dual (z : Int) : Prop := ∀ k, S.K k → S.Mem (z+k)
def AlmostSymmetric : Prop := ∀ k m, S.K k → S.M m → S.M (k+m)
def NearlyGorenstein : Prop := ∀ m, S.M m → ∃ k z, S.K k ∧ S.Dual z ∧ m = k+z

def Problem20 : Prop := ∀ S : NumSemigroup, S.EmbDim 5 → S.NearlyGorenstein →
  ∀ t, S.HasType t → t ≤ 5 ∧ (t = 5 → S.AlmostSymmetric)

theorem problem20 : Textbook.Problem20
\end{verbatim}
\endgroup
Here \texttt{Span P} is the submonoid of $\NN$ generated by the numbers with the property \texttt{P}, so \texttt{Span (· ∈ G)} is generated by the members of the list \texttt{G}. In words, \texttt{K} is the canonical ideal, \texttt{Dual} is $S-K(S)$, and
\texttt{NearlyGorenstein} says that $S\setminus\{0\}\subseteq K(S)+(S-K(S))$. A second version of the theorem uses the definitions
\eqref{eq:AS} and \eqref{eq:NG}. The semigroups of Example~\ref{ex:sharp} are
also verified formally.

The theorem depends only on the three standard axioms of Lean, which are \lean{propext}, \lean{Quot.sound} and \lean{Classical.choice}. In particular the finite computations are evaluated by the kernel, and
compiled code is not trusted. The programs that found the certificates are not part of the trusted
base, because only the certificates are read by the checker.

The formal proof follows the route of this paper, with some differences. For instance,
Corollary~\ref{cor:three} is obtained in Lean from a variant of the count, before the identity
\eqref{eq:identity} is available, and the enumeration in Theorem~\ref{thm:as} is replaced by an equivalent weighted
count. Theorem~\ref{thm:nocross} is formalized before Theorem~\ref{thm:own}, on which it does not depend. That every colour occurs in some column is a consequence of Theorem~\ref{thm:own} here, but has a separate, earlier proof in Lean. For Theorem~\ref{thm:lone} the formal proof shows more, namely that under the stated condition on the columns the type is exactly four, for every almost symmetric semigroup with five generators. The last step in the outline above is a shortcut that applies to large semigroups. Theorem~\ref{thm:three} is \lean{twoInputs132} applied to \lean{lastCase115}, which
settles the last cases. Theorems~\ref{thm:twice}, \ref{thm:nn} and~\ref{thm:mn} are stated in Lean with the results that precede
them, such as Theorems~\ref{thm:nocross} and~\ref{thm:three}, as hypotheses, and Theorem~\ref{thm:twice} is stated for the smaller element of a colour. The theorem
\lean{twiceOfCore128} has one more hypothesis, which \lean{core132} derives from \lean{nn129} and \lean{mn129}. Lemma~\ref{lem:val} is used in Lean in the
form of lower bounds. Table~\ref{tab:names} lists the formal
counterparts of the main statements.

\begin{table}[ht]\centering\small
\begin{tabular}{ll}\toprule
Statement & Lean names\\\midrule
Lemma~\ref{lem:tri}, Lemma~\ref{lem:pure} & \lean{pointMass}, \lean{singleReturn}\\
Theorem~\ref{thm:unit} & \lean{unitType}\\
Lemma~\ref{lem:opp}, Lemma~\ref{lem:val} & \lean{opp113}, \lean{pureBound113}, \lean{loneBound113}\\
Theorem~\ref{thm:identity}, Corollary~\ref{cor:three} & \lean{identity117}, \lean{threeInputs113}, \lean{only113}\\
Theorem~\ref{thm:own} & \lean{owned120}, \lean{rigidPair}, \lean{midOwn}\\
Proposition~\ref{prop:W} & \lean{common113}, \lean{cut113}, \lean{commonSupport113}\\
Lemma~\ref{lem:cap} & \lean{centerCap107}, \lean{threeCycleImpossible}\\
Lemma~\ref{lem:collision}, cases of Section~\ref{sec:nas} & \lean{ng106}\\
Proposition~\ref{prop:grading} & \lean{gcdOne}, \lean{multE}, \lean{chainHyp116N}, \lean{theoremB}\\
Lemma~\ref{lem:knap}, Theorem~\ref{thm:aligned} & \lean{orbit}, \lean{alignedVisible116N}\\
Theorem~\ref{thm:main} & \lean{p20}, \lean{problem20}\\\bottomrule
\end{tabular}
\caption{Formal counterparts.}\label{tab:names}
\end{table}

\paragraph{Verification.} The proof of Theorem~\ref{thm:main} consists of $2{,}648$ modules. All of them were compiled with
Lean 4.19.0, starting from an empty directory, and the compilation succeeded. The axioms reported by Lean for
\lean{p20}, \lean{problem20}, \lean{nn129} and \lean{mn129} are the three listed above. The development is
available as the package \texttt{NS-P20-Lean}, version 1.0.0 (commit \texttt{d6e0b5a}), at \url{https://github.com/stksk310/NS-P20-Lean}, and is archived on Zenodo \cite{NSP20Lean}. A separate build of this package with Lake, which
also contains the examples, succeeded as well ($2{,}650$ modules). Either build takes four to five hours on a machine with four
cores and 16~GB of memory.

\appendix
\section{Every colour has an exclusive column}\label{app:own}
This appendix proves Theorem~\ref{thm:own}. Let $S$ be large, and let $\{p,q\}$ with $q=F-p$ be a colour without an exclusive
column. By Theorem~\ref{thm:identity} it has no surplus and no slack, so by the proof of that theorem it has no debt
either. All its rows have value $4$, and equality holds in Lemma~\ref{lem:opp} for all $i\ne j$. By
Lemma~\ref{lem:val} a mixed row has a support of size two, and a pure row lies in a column with
exactly two entries whose labels belong to different colours. So all weights
$w(p,i,j)$ are $0$ or $2$. We draw an arrow $i\to j$ \emph{in layer $p$} if $w(p,i,j)=2$. This
means that $p+i$ uses $j$, or that $(p,i)$ is pure and $p+i-j\in P\setminus\{q\}$. Layer $q$ is defined in the same way. If $p=q$ there is one layer. Then:
\begin{itemize}
\item in each layer every vertex has out-degree $2$;
\item for $i\ne j$ there is an arrow $i\to j$ in layer $p$ if and only if there is no arrow $j\to i$ in
layer $q$. So also all in-degrees are $2$.
\end{itemize}

\subsection{Two layers: preparations}
Until Section~\ref{sec:mid} let $p\ne q$.

\begin{lemma}\label{lem:M}
The ten elements $p+i,q+i$ $(i\in G)$ are different, and no difference of two of them is in $S$. In
particular, if one of them is a multiple $\mu y$ of a generator $y$, then in every factorization of any other
the coefficient of $y$ is less than $\mu$.
\end{lemma}
\begin{proof}
If $p+i=q+j$, then $i\ne j$, $p+i-j=q$ and $q+j-i=p$. Then neither $i\to j$ in layer $p$ nor $j\to i$ in layer $q$, which is
impossible. Let $V$ be one of the ten elements, belonging to the generator $i$, and let $V+W$ be another one with
$W\in S\setminus\{0\}$. If $i\to j$ is an arrow of the row of $V$, then $V-j\in S\cup P$ and so
$V+W-j\in S$. Also $V+W-i\in S$. So $V+W$ uses $i$ and two further generators, but all supports have
size at most two.
\end{proof}

\begin{lemma}\label{lem:N}
If $(p,i)$ and $(q,j)$ are pure and $i\ne j$, then $U(p+i)=\{j\}$ or $U(q+j)=\{i\}$.
\end{lemma}
\begin{proof}
Otherwise $p+i-j\in P$ by \eqref{eq:tri}. Theorem~\ref{thm:nocross} gives $p+i-j=q$, so $p+i=q+j$.
\end{proof}

Call $\{i,j\}$ \emph{red} if both arrows between $i$ and $j$ are present in layer $p$, and \emph{blue} if none is. In
layer $q$ the colours red and blue are exchanged, and the other arrows have the same direction. Each
vertex is in as many red pairs as blue pairs, and has as many incoming as outgoing single arrows. Let
$\rho$ be the number of red pairs, which is also the number of blue pairs.

\begin{lemma}\label{lem:shapes}
Up to isomorphism and exchange of $p$ and $q$, layer $p$ is one of the following graphs.
\begin{enumerate}
\item[\textup{(T)}] $\rho=0$: the arrows are $i\to i+1$ and $i\to i+2$ modulo $5$.
\item[\textup{(D)}] $\rho=2$: the vertices are $X_0,X_1,h,Y_0,Y_1$, the red pairs are $X_0X_1$ and $Y_0Y_1$, and the single arrows form
the two cycles $X_i\to h\to Y_i\to X_i$ $(i=0,1)$.
\item[\textup{(H)}] $\rho=3$: the vertices are $h,x_0,x_1,x_2,x_3$, the red pairs are $hx_0$, $hx_2$, $x_1x_3$, and the
single arrows are $x_0\to x_1\to x_2\to x_3\to x_0$.
\item[\textup{(C)}] $\rho=5$: the red pairs form a pentagon, the blue pairs its complement, and there are no single arrows.
\end{enumerate}
\end{lemma}
\begin{proof}
The red and the blue graph are disjoint and have the same degree at each vertex. If $\rho=0$, the graph is a tournament with all
degrees $2$, and this is unique. The case $\rho=1$ is impossible. If $\rho=2$, the red pairs are disjoint, since two pairs with
a common vertex are determined by their degrees. The red and blue pairs form a $4$-cycle with alternating colours, and the
six single arrows form two $3$-cycles through the fifth vertex $h$, each containing a diagonal of the $4$-cycle. The two vertices with an arrow to $h$ are
adjacent in the $4$-cycle, and after exchanging $p$ and $q$ if necessary they form a red pair. If $\rho=3$, the red graph is not a triangle, a star or a path with
three edges, since then the blue graph could not be disjoint from it with equal degrees. So it is a path $x_0hx_2$ and a disjoint pair $x_1x_3$, and
the blue pairs are $hx_1,hx_3,x_0x_2$. The four remaining pairs form a $4$-cycle, which must be oriented
cyclically. If $\rho=4$, only two single arrows would remain, and they cannot be balanced at every vertex. If
$\rho=5$, all red degrees are $2$.
\end{proof}

We write factorizations with unknown coefficients in $\NN$. For each of the ten elements we
fix a factorization, which contains both elements of the support if such a factorization exists. If it does not exist but the support has two
elements, we may choose between a multiple of the first and a multiple of the second. A
factorization is always allowed to have zero coefficients. We say that an element is a \emph{single
power} if the chosen factorization involves only one generator. By \emph{forbidden} generators for $p+i$ we mean those outside the end points of its two arrows. They do not belong to $U(p+i)$.

\subsection{Shape T}
Both layers have the arrows $i\to i+1,i+2$. Write
\[
 p+n_i=A_in_{i+1}+B_in_{i+2},\qquad q+n_i=C_in_{i+1}+E_in_{i+2}\qquad(i\in\ZZ/5).
\]
As $\pm(p-q)\notin S$, the numbers $A_i-C_i$ and $E_i-B_i$ are both positive or both negative. Suppose they are
positive, and denote them by $u_i,v_i$, so $p-q=u_in_{i+1}-v_in_{i+2}$. Adding this to $q+n_{i+1}$ we find $p+n_{i+1}$, for which
$n_{i+1}$ is forbidden. Subtracting it from $p+n_{i-1}$ we find $q+n_{i-1}$, for which $n_{i+2}$ is forbidden. So
\[
 v_i>C_{i+1},\qquad u_i>B_{i-1}.
\]
If the signs for $i+1$ were negative, then, with the layers exchanged, the second inequality would read
$C_{i+1}-A_{i+1}>E_i$, whereas $E_i\ge v_i>C_{i+1}$. So the signs are the same for all $i$, and we may assume that they are
positive. The number
\[
 q+n_{i-1}=(p+n_{i+1})+(q+n_{i-1})-(p+n_i)+n_i-n_{i+1}
\]
has coefficient $E_{i-1}-A_i-1$ at $n_{i+1}$ and $A_{i+1}-B_i\geq u_{i+1}-B_i>0$ at $n_{i+2}$, and the others are
nonnegative. As $n_{i+2}$ is forbidden, $E_{i-1}\le A_i$. Now replace $p+n_i$ by $q+n_i$ on the right:
\[
 p+n_{i-1}=(C_{i-1}+1)n_i+(E_{i-1}-C_i-1)n_{i+1}+(A_{i+1}-E_i)n_{i+2}+B_{i+1}n_{i+3}.
\]
All coefficients are nonnegative, since $E_{i-1}\ge v_{i-1}>C_i$, and $A_{i+1}\ge E_i$ by the inequality just proved, for $i+1$ in place of $i$. Since $n_{i+2}$ and $n_{i+3}$ are forbidden, $A_{i+1}=E_i$ and
$B_{i+1}=0$. So $p+n_{i+1}=A_{i+1}n_{i+2}$ is a single power, and $q+n_i$ contains $n_{i+2}$ with the same
coefficient. This contradicts Lemma~\ref{lem:M}.

\subsection{Shape C}
Write
\[
 p+n_i=L_{i-1}n_{i-1}+R_{i+1}n_{i+1},\qquad q+n_i=l_{i-2}n_{i-2}+r_{i+2}n_{i+2}\qquad(i\in\ZZ/5).
\]
Let $P_i$ and $Q_i$ denote the vectors obtained from these factorizations by subtracting $n_i$. Their
values are $p$ and $q$. We write vectors in the order $n_0,\dots,n_4$.

\emph{Step 1: if $R_0\ge L_0$, then $R_2>L_2$.} Suppose $R_0\ge L_0$ and $L_2\ge R_2$. The vector
\[
 P_3+P_4-P_1=(R_0-L_0,\,1,\,L_2-R_2,\,L_3-1,\,R_4-1)
\]
has value $p$. If $L_3>0$, adding $n_4$ shows that $p+n_4$ uses $n_1$, and if $R_4>0$, then $p+n_3$ uses $n_1$. Both are
forbidden. So $L_3=R_4=0$, and $p+n_4=R_0n_0$, $p+n_3=L_2n_2$ are single powers. By Lemma~\ref{lem:M},
$R_0>L_0$ and $L_2>R_2$. Adding $Q_1$ to the vector above gives a vector of value $F$, so $q+n_1$ has no
factorization containing both $n_3$ and $n_4$. The situation is symmetric under $n_i\mapsto n_{2-i}$, so
we may assume that the chosen one is $q+n_1=r_3n_3$. If $p+n_4$ had support of size two, it would also be a
multiple of $n_3$, against Lemma~\ref{lem:M}. So $(p,n_4)$ is pure with support $\{n_0\}$, and by
Lemma~\ref{lem:N} the row $(q,n_1)$ is not pure. So $q+n_1$ is also a multiple of $n_4$. By Lemma~\ref{lem:M} $q+n_2$ is neither
a multiple of $n_0$ nor of $n_4$, so $l_0,r_4\ge1$. Now
\begin{align*}
 P_3+Q_2-P_1+n_3-n_4&=(l_0-L_0,\,1,\,L_2-R_2-1,\,0,\,r_4-1),\\
 P_3+Q_1-Q_0+n_1&=(1,\,0,\,L_2-r_2,\,r_3-l_3-1,\,0).
\end{align*}
The first has value $q+n_3-n_4\notin S$, so $L_0>l_0\ge1$. The second has value $p+n_1$ and is
nonnegative by Lemma~\ref{lem:M}. As $n_3$ is forbidden, the third generator does not occur, and comparing with the factorization of $p+n_1$ gives
$(L_0-1)n_0=(L_2-r_2-R_2)n_2$. The left side is positive and smaller than $R_0n_0$. So $R_0n_0=p+n_4$ uses $n_2$, a
contradiction.

\emph{Step 2: normalization.} By Step 1, applied repeatedly, either $R_i>L_i$ for all $i$ or $R_i<L_i$ for all
$i$. In the same way $r_i-l_i$ has constant sign. Reversing the order of the $n_i$ we may assume $R_i>L_i$. If $r_i<l_i$, we exchange $p$ and
$q$ and put $n_i'=n_{-2i}$, and then both differences are positive. So we assume $R_i>L_i$ and $r_i>l_i$ for all $i$.

\emph{Step 3: $R_i>r_i$ for all $i$.} Otherwise we may assume $R_3\le r_3$. The vector
\[
 P_0+Q_1-P_2+n_0=(0,\,R_1-L_1-1,\,1,\,r_3-R_3,\,L_4+l_4)
\]
is nonnegative and has value $q+n_0$, for which $n_1$ and $n_4$ are forbidden. So $R_1=L_1+1$ and
$L_4=l_4=0$. Hence $p+n_0=R_1n_1$ is a single power. By Lemma~\ref{lem:M} $q+n_4$ is not a multiple of $n_1$, so
$l_2\ge1$ and $r_2\ge2$. Then $P_2+Q_0-P_0+n_1=(0,0,r_2-1,R_3+l_3,0)$ has value $q+n_1$ and uses the forbidden
$n_2$, a contradiction.

\emph{Step 4.} By Lemma~\ref{lem:M} and Step 3, no $q+n_i$ is a single power, so $l_i\ge1$ and $r_i\ge2$ for all
$i$. Then
\[
 P_1+Q_1+Q_4-Q_0=(L_0+1,\,r_1-2,\,R_2+l_2-r_2,\,r_3-l_3,\,l_4-1)
\]
is nonnegative and has value $p+q=F$, a contradiction.

\subsection{Shape H}
Indices are modulo $4$. Let $f_i=p$ for even $i$ and $f_i=q$ for odd $i$. We have
\begin{align*}
 f_i+x_i&=a_ih+b_ix_{i+1},& f_{i+1}+x_i&=c_ix_{i+2}+d_ix_{i+1},& f_i+h&=u_ix_i+u_{i+2}x_{i+2}.
\end{align*}
Let $A_i,B_i,Z_i$ be the vectors obtained by subtracting $x_i,x_i,h$ respectively, of values $f_i,f_{i+1},f_i$. We write vectors in the order $h,x_0,x_1,x_2,x_3$. The
rotation $x_i\mapsto x_{i+1}$ together with the exchange of $p$ and $q$ is a symmetry. So we may assume
$a_0\le a_2$ and $a_1\le a_3$. We shall read off consequences of three identities.
\begin{align*}
 A_2+B_0-A_0&=(a_2-a_0,\,0,\,d_0-b_0,\,c_0-1,\,b_2) &&\text{value }q,\\
 A_0+A_1-B_0&=(a_0+a_1,\,0,\,b_0-d_0-1,\,b_1-c_0,\,0)&&\text{value }p,\\
 A_3+B_0-A_1&=(a_3-a_1,\,b_3-1,\,d_0+1,\,c_0-b_1,\,-1)&&\text{value }q.
\end{align*}
If $c_0=0$, then $q+x_0$ is a single power of $x_1$, so $d_0>b_0$, and the first identity shows that $q+x_2$ uses
$x_1$, which is forbidden. So $c_0\ge1$, and the first identity gives $b_0>d_0$. The second gives $c_0>b_1$. The third gives
$b_3=0$, because $x_1$ is forbidden for $q+x_3$. So $q+x_3=a_3h$ is a single power. By Lemma~\ref{lem:M} $a_3$ is
larger than all other coefficients of $h$, and $b_2>0$.

\emph{$(q,x_3)$ is pure.} Otherwise we may choose the other single power for $q+x_3$ instead, so that $a_3=0$. Then
$a_3\le a_1$ and $a_0\le a_2$, and the argument just given, applied after a rotation that moves $x_3,x_0$ to
$x_0,x_1$, yields $b_2=0$, a contradiction.

By Lemma~\ref{lem:N} $(p,x_0)$ is not pure. If $h$ and $x_1$ did not occur together in a factorization of $p+x_0$, it would also be a multiple of $h$, against
Lemma~\ref{lem:M}. So $a_0>0$. We use four more identities.
\begin{align*}
 A_3+Z_0-A_1&=(a_3-a_1-1,\,u_0,\,1,\,u_2-b_1,\,-1)&&\text{value }p,\\
 A_2+B_3-A_0&=(a_2-a_0,\,d_3+1,\,c_3-b_0,\,-1,\,b_2-1)&&\text{value }p,\\
 Z_0+A_0-B_3&=(a_0-1,\,u_0-d_3-1,\,b_0-c_3,\,u_2,\,1)&&\text{value }p,\\
 B_3+B_0-Z_0&=(1,\,d_3-u_0-1,\,c_3+d_0,\,c_0-u_2,\,-1)&&\text{value }q.
\end{align*}
The first gives $u_2\le b_1$, since $x_2$ is forbidden for $p+x_3$. The second gives $b_0>c_3$, since $x_0$ is forbidden for
$p+x_2$. The third gives $d_3>u_0$, since $x_3$ is forbidden for $p+x_0$. Now $c_0>b_1\ge u_2$, and the fourth shows that
$q+x_3$ uses $x_2$, a contradiction.

\subsection{Shape D}
For $i\in\{0,1\}$ let $i^*=1-i$. We have
\begin{align*}
 p+X_i&=a_iX_{i^*}+b_ih,& q+X_i&=d_ih+c_iY_{i^*},& p+Y_i&=e_iX_i+f_iY_{i^*},\\
 p+h&=r_0Y_0+r_1Y_1,& q+h&=s_0Y_0+s_1Y_1,& U(q+Y_i)&\subseteq\{X_0,X_1\}.
\end{align*}
Let $A_i,B_i,C_i$, $R,T$ be the vectors obtained from the first five by subtracting $X_i,X_i,Y_i,h,h$. Vectors are written in the order
$X_0,X_1,h,Y_0,Y_1$. As in shape T, $r_0-s_0$ and $s_1-r_1$ have the same sign and are not zero, and exchanging
the indices $0,1$ everywhere we may assume that they are positive. Since $q+Y_1=(p+Y_1)-(R-T)$ does not use $Y_1$ and
$p+X_0=(q+X_0)+(R-T)$ does not use $Y_0$,
\begin{equation}\label{eq:D1}
 r_0>s_0+f_1,\qquad s_1>r_1+c_0 .
\end{equation}

\emph{Step 1: $d_0\ge b_0,b_1,d_1$.} If one of these inequalities failed, then one of the vectors
\begin{align*}
 A_0+T-B_0&=(0,\,a_0,\,b_0-d_0-1,\,s_0,\,s_1-c_0),\\
 A_1+T-B_0+X_1&=(a_1+1,\,0,\,b_1-d_0-1,\,s_0,\,s_1-c_0),\\
 B_1+T-B_0+X_1&=(1,\,0,\,d_1-d_0-1,\,s_0+c_1,\,s_1-c_0)
\end{align*}
would be nonnegative. Their values are $p$, $p+X_1$ and $q+X_1$. The first is not in $S$, the second does not use $Y_1$, and
the third does not use $X_0$.

\emph{Step 2: $b_0=0$.} Suppose $b_0>0$. Then
$A_0+R-C_1+X_0=(0,a_0-e_1,b_0-1,r_0-f_1,r_1+1)$ has value $p+X_0$, for which $Y_1$ is forbidden. So $e_1>a_0$.
Then $C_1+B_0-A_0=(0,e_1-a_0,d_0-b_0,f_1,c_0-1)$ has value $q$, so $c_0=0$. So $q+X_0=d_0h$ is a single power and
$d_0>b_0$ by Lemma~\ref{lem:M}. Adding $Y_1$ shows that $q+Y_1$ uses $h$, a contradiction.

\emph{Step 3: $b_1=0$.} Suppose $b_1>0$. If $a_1=0$, then $p+X_1$ would be a single power of $h$, against $d_0\ge b_1$ and
Lemma~\ref{lem:M}. So $a_1>0$. We go through the following list. Each vector would be nonnegative if the
conclusion were false, and would then use a forbidden generator, which is given in the last column.
\begin{center}\small
\begin{tabular}{@{}l@{\ }lll@{}}\toprule
vector & & conclusion & forbidden\\\midrule
$A_1+B_0-B_1+Y_0$&$=(a_1-1,\,0,\,b_1+d_0-d_1,\,1-c_1,\,c_0)$&$c_1\ge2$&$h$\\
$C_0+B_0-A_1+Y_0$&$=(e_0-a_1-1,\,1,\,d_0-b_1,\,0,\,f_0+c_0)$&$e_0\le a_1$&$h$ or $Y_1$\\
$A_1+R-C_0+X_1$&$=(a_1-e_0,\,0,\,b_1-1,\,r_0+1,\,r_1-f_0)$&$f_0>r_1$&$Y_0$\\
$C_0+B_1-R+X_1$&$=(e_0,\,0,\,d_1+1,\,c_1-r_0-1,\,f_0-r_1)$&$c_1\le r_0$&$Y_1$\\
$B_0+R-B_1+X_0$&$=(0,\,1,\,d_0-d_1-1,\,r_0-c_1,\,r_1+c_0)$&$d_0=d_1$&$Y_0$ or $Y_1$\\
$C_0+B_1-B_0+X_1$&$=(e_0+1,\,0,\,0,\,c_1-1,\,f_0-c_0)$&$f_0<c_0$&$Y_0$\\
$A_1+B_0-C_0+X_1$&$=(a_1-e_0-1,\,0,\,b_1+d_0,\,1,\,c_0-f_0)$&$e_0\ge a_1$&$Y_1$\\
$C_0+B_1-A_1+h$&$=(e_0-a_1,\,0,\,d_1-b_1+1,\,c_1-1,\,f_0)$&contradiction&$h$\\\bottomrule
\end{tabular}
\end{center}
In the second line, if $c_0=0$ then $q+X_0$ is a single power of $h$, and $d_0>b_1$ by Lemma~\ref{lem:M}. In the fifth line, if $r_1=c_0=0$ then $p+h$ is a single power of $Y_0$, and $r_0>c_1$ by Lemma~\ref{lem:M}. So a forbidden generator does occur in both cases.

\emph{Step 4.} The arguments of Steps 1--3 hold for every choice of the factorizations of the $p+X_i$, $q+X_i$, $p+Y_i$. So $b_0=b_1=0$ for
every choice, and $(p,X_0)$ and $(p,X_1)$ are pure. Their arrows to $h$ therefore mean that
$v:=p+X_0-h\in P$. Its reflection is $w:=q+h-X_0\in P$. By Lemma~\ref{lem:M}, $q+Y_i$ is neither a multiple of $X_0$ nor of $X_1$, so it has a factorization containing both. Replacing
$X_0$ by $h$ we see that $w+Y_i$ uses $X_1$. By \eqref{eq:tri} $v+X_1$ uses neither $Y_0$ nor $Y_1$. It does not
use $X_0$, since otherwise $p+X_1=(v+X_1)+h-X_0$ would use $h$. So $v+X_1$ is a multiple of $h$, and by Lemma~\ref{lem:pure} it is $D_h=(\alpha_h-1)h$. If
$d_0\ge\alpha_h-1$, then $q+X_0=v+X_1+W$ with $W\in S$. If $W\ne0$, then $q+X_0$ uses $X_1$, which is forbidden. If $W=0$,
then $q+h=p+X_1$, against Lemma~\ref{lem:M}. So $d_0\le\alpha_h-2$. But then
\[
 p+X_1-h=(v+X_1)-(q+X_0)+(q+h)-h=(\alpha_h-2-d_0)h+s_0Y_0+(s_1-c_0)Y_1\in S,
\]
and $p+X_1$ uses $h$, although it is pure with support $\{X_0\}$. This contradiction finishes the case $p\ne q$.

\subsection{The midpoint}\label{sec:mid}
Now let $p=q=f=F/2$. There is one layer, and it is its own reversed complement. So it is a tournament,
and we can number the generators such that the arrows are $i\to i+1,i+2$. For any choice of factorizations
\begin{equation}\label{eq:mid}
 f+n_i=a_{i+1}n_{i+1}+b_{i+2}n_{i+2}\qquad(i\in\ZZ/5),\quad a_j,b_j\ge0.
\end{equation}
We show that there is at most one non-midpoint colour with an exclusive column. By the part already proved every non-midpoint colour has one, so
this gives $|P|\le3$, a contradiction.

\emph{Direction.} If $a_j\ge b_j$, then the rows $j-1$ and $j-2$ give
\begin{equation}\label{eq:mid1}
 (a_{j-1}+1)n_{j-1}=n_{j-2}+(a_j-b_j)n_j+b_{j+1}n_{j+1}.
\end{equation}
As $n_{j-1}$ and $n_{j-2}$ are different minimal generators, the last two terms are not both zero, and $a_{j-1}>0$. If $b_{j-1}>a_{j-1}$, we could use
\eqref{eq:mid1} in the row $j-3$, and $f+n_{j-3}$ would use the forbidden $n_j$ or $n_{j+1}$. So $a_{j-1}\ge b_{j-1}$. Hence either
$a_j\ge b_j$ for all $j$ (\emph{positive}) or $a_j<b_j$ for all $j$ (\emph{negative}). Changing the factorization of one row
affects only two values of $j$, so the direction does not depend on the choices.

\emph{Uniqueness.} Suppose that row $i$ has two factorizations, and let $u=i+1$, $w=i+2$. Their difference
gives $An_u=Bn_w$ with $A,B>0$. One of the two factorizations has $a_u\ge A$ and the other has $b_w\ge B$. In the positive case choose
the latter. Then $a_w\ge b_w\ge B$, and in row $w-1=u$ we can replace $Bn_w$ by $An_u$. So $f+n_u$ uses $n_u$, a contradiction. In the
negative case choose the former. Then $b_u>a_u\ge A$, and in row $u-2$ we find $n_w$, which is forbidden. So the factorizations \eqref{eq:mid} are unique. In particular $a_jn_j$ and $b_jn_j$ have
only the obvious factorization, and
$\alpha_{n_j}-1\ge\max(a_j,b_j)$.

\begin{lemma}\label{lem:entry}
Let $f+n_i=D_y+\mu z$ with $\mu\ge0$ and $\{y,z\}=\{n_{i+1},n_{i+2}\}$. If $v=D_y-s\in P$ with $s\in G$ and $v\ne f$, then $s=z$.
\end{lemma}
\begin{proof}
If $\mu=0$, then $(f,n_i)$ is pure with support $\{y\}$ and $f+n_i-s=v\in P\setminus\{f\}$, so there is an arrow from
$n_i$ to $s$ and $s=z$. Let $\mu>0$ and suppose $s\ne z$. Clearly $s\ne y$. So $f+n_i-s\notin S$, and by
\eqref{eq:tri} the reflection $f+s-n_i$ is in $S\cup P$. Then $F-v=(f+s-n_i)+\mu z\in S$, a contradiction.
\end{proof}

\emph{Negative direction.} Put $c_j=b_j-a_j-1\ge0$, $H_j=c_jn_j$ and $W=3f-\sum a_jn_j$. Adding the five rows \eqref{eq:mid} gives
$5f=\sum(a_j+b_j-1)n_j$, hence $2W=f+\sum H_j$. The elements $g_i=b_{i+1}n_{i+1}-n_i$ satisfy $g_i+g_{i+1}=f+H_{i+1}$, and
taking alternating sums we get
\begin{equation}\label{eq:mid2}
 W+n_i=b_{i+1}n_{i+1}+H_{i+2}+H_{i+4}\in S .
\end{equation}
Suppose $W\in S$, and let $z=(z_j)$ be a factorization of $W$. Then $a+z$ is a factorization of $3f$. If $z_j\ge b_j$ for some $j$, we can subtract from it the
factorization of $f+n_{j-2}$, which is $a_{j-1}n_{j-1}+b_jn_j$, and get $2f-n_{j-2}\in S$. If $z_j<b_j$ for all
$j$, then the factorization $a+b-(1,\dots,1)$ of $5f$ minus $a+z$ is a factorization of $2f$. Both are impossible, as $2f=F$. So $W\in\PF(S)$. If $W=f$ or $W=2f$, then $\sum a_jn_j$ is $2f$ or $f$,
which is not in $S$. So $W$ and $Q=F-W$ form a non-midpoint colour.

Consider a column $n_r$ and put $j=r-2$. If $c_j>0$, then \eqref{eq:mid2} shows that $W+n_s$ uses $n_j$ for
$s=j-1,j-2,j+1$. By \eqref{eq:tri} $Q+n_j$ uses none of these $n_s$, and it does not use $n_j$. So it is a multiple of $n_r$, and equals $D_{n_r}$ by Lemma~\ref{lem:pure}. If
$s\ne j$ and $v=D_{n_r}-n_s\in P$, then $F-v=W+n_s-n_j$. This is in $S$ if $s\in\{j-1,j-2,j+1\}$, which is impossible, and $s=r$ is
impossible too. So all entries of the column are labelled $Q$. If $c_j=0$, we subtract \eqref{eq:mid2} for
$i=r$ from that for $i=r-1$ and obtain
\[
 (b_r+1)n_r=n_{r-1}+(b_{r+1}-c_{r+1})n_{r+1}+H_{r+2}+H_{r-1} ,
\]
so $D_{n_r}=b_rn_r$. By Lemma~\ref{lem:entry}, applied to row $r-2$, every entry of column $n_r$ with a label other than $f$ comes from $n_{r-1}$. Its
label is $b_rn_r-n_{r-1}=W-H_{r+1}$, which is in $\PF(S)$ only if it equals $W$. So all labels other than
$f$ in all columns belong to the colour $\{W,Q\}$, and there is only one non-midpoint colour with an exclusive column.

\emph{Positive direction.} By \eqref{eq:mid1} all $a_j>0$ and $D_{n_j}=a_jn_j$. Let $\mathcal A$ be the set of $j$ such that column
$n_j$ is not empty, and let $\mathcal M=\{j:b_{j+1}=0\}$. The midpoint is a label in column $n_j$ if and
only if $j\in\mathcal M$. No column is exclusive for the midpoint. By Lemma~\ref{lem:entry}, applied to row $j-1$, every label other than $f$ in column
$n_j$ comes from $n_{j+1}$. So for $j\in\mathcal A$
\[
 v_j:=a_jn_j-n_{j+1}\in P\setminus\{f\},
\]
and this is the only label other than $f$. If $a_j=b_j$, then Lemma~\ref{lem:entry} also applies to row $j-2$ and shows that the label comes from
$n_{j-1}$, a contradiction. So $a_j>b_j$ for $j\in\mathcal A$. We claim that
\begin{equation}\label{eq:mid3}
 j\in\mathcal A\ \Longrightarrow\ \{j-1,j+2\}\cap\mathcal A=\emptyset\ \text{ or }\ j+2\in\mathcal M .
\end{equation}
By rotation let $j=1$. Take a factorization of $v_1+n_3$ and add $(b_2+1)n_2$. As $v_1+n_2=a_1n_1$ and $f+n_0=a_1n_1+b_2n_2$, this gives
a factorization $z$ of $f+n_0+n_3$ with $z_2>b_2$.

Let $e_i$ be the unit vectors of $\ZZ^5$ and let $\mathcal R$ be the matrix with rows
$\mathcal R_i=-e_i+a_{i+1}e_{i+1}+b_{i+2}e_{i+2}$, which have value $f$. We claim that $\mathcal R$ is invertible, and that a real
row vector $t$ is integral if $t\mathcal R$ and $\sum t_i$ are. Let $t\mathcal R$ and $\sum t_i$ be integral, and let $\vartheta_i\in[0,1)$ be the fractional part of $t_i$. Then
$\vartheta\mathcal R$ is integral with entries at least $-\vartheta_i>-1$, so it is nonnegative, and it is a factorization of
$(\sum\vartheta_i)f$. The same holds for $-t$. If $t$ is not integral, both sums $\sum\vartheta_i$ are positive integers, and they add up to the number of nonintegral
$t_i$, which is at most $5$. So one of them is $1$ or $2$, and $f\in S$ or $2f\in S$, a contradiction. If $t\mathcal R=0$, then
$\sum t_i=0$ by comparing values. The same is true for all real multiples of $t$, so all of them are integral and $t=0$.

So $z=e_0+e_3+t\mathcal R$ with $t\in\ZZ^5$ and $\sum t_i=1$. With $\epsilon_0=\epsilon_3=1$ and
$\epsilon_1=\epsilon_2=\epsilon_4=0$, $z\ge0$ means
\begin{equation}\label{eq:mid4}
 t_k\le a_kt_{k-1}+b_kt_{k-2}+\epsilon_k\qquad(k\in\ZZ/5).
\end{equation}
If $t\ge0$, then $t$ is a unit vector $e_k$, and \eqref{eq:mid4} shows $\epsilon_k=1$. Then $z_2\le b_2$, a contradiction. So $t$
has a negative entry.

We note that if $t_l<0<t_{l+1}$, then $t_{l-1}>0$. This follows from \eqref{eq:mid4} at $l+1$, because $a_{l+1}t_l+\epsilon_{l+1}\le0$.

\emph{(i) Suppose that $t_{h_0}<0$ and $t_{h_0+1}\le0$ for some $h_0$.} Going on from $h_0$, let $k$ be the first position with
$t_k>0$, which exists as $\sum t_i=1$, and let $h$ be the last position before $k$ with $t_h<0$. If $k=h+1$, then $h\ne h_0$, and
$t_{h-1}>0$ by the remark, against the choice of $k$. So the entries between $h$ and $k$ are zero, and the distance $k-h$ is $2$, $3$ or $4$. By
\eqref{eq:mid4} at $k$, $t_k=\epsilon_k=1$. If the distance is $4$, then $\sum t_i=t_h+1<1$, a contradiction.

If the distance is $2$, then $b_k=0$, so $h+1\in\mathcal M$. As $\epsilon_{h+2}=1$ and $0,3$ are not neighbours modulo $5$, $\epsilon_{h+1}=0$. Since $\mathcal M\subseteq\mathcal A$, we have
$a_{h+1}>b_{h+1}$. By \eqref{eq:mid4} at $h+1$, $t_{h-1}>-t_h\ge1$. As the sum is $1$, $t_{h-2}<0$. But $h-3=k$ modulo $5$, so $t_{h-3}=1$, and \eqref{eq:mid4} at $h-1$ gives
$t_{h-1}\le-a_{h-1}+b_{h-1}+1\le1$, a contradiction.

If the distance is $3$, then $k=h+3$ and $\epsilon_{h+2}=0$, and \eqref{eq:mid4} at $h+2$ gives $b_{h+2}=0$. So again $a_{h+1}>b_{h+1}$. From the sum, $t_{h-1}=-t_h$, and
\eqref{eq:mid4} at $h+1$ gives $\epsilon_{h+1}=1$. Together with $\epsilon_{h+3}=1$ this means $h=2$. So $b_4=0$ and $3\in\mathcal M$, as claimed in
\eqref{eq:mid3}.

\emph{(ii) Suppose that every negative entry is directly followed by a positive one.} Let $t_h<0$. Then $t_{h-1}>0$ by the remark. By \eqref{eq:mid4} at $h+1$ and $a_{h+1}\ge b_{h+1}$ we have $t_{h-1}+t_h\ge0$, and
if this is $0$, then $\epsilon_{h+1}=1$, $a_{h+1}=b_{h+1}$ and $t_{h+1}=1$. The pairs $\{h-1,h\}$ for the different
negative entries are disjoint, and there is a positive entry outside all of them. As $\sum t_i=1$, all the pairs have sum $0$ and exactly one other entry is
nonzero. If there is only one negative entry, the nonzero entries are $t_{h-1}=-t_h$ and $t_{h+1}=1$. Then \eqref{eq:mid4} at
$h-1$ gives $\epsilon_{h-1}=1$, and with $\epsilon_{h+1}=1$ we get $h=4$ and $z_2=b_2$, a contradiction. If there are two negative entries, the positions after them are
$0$ and $3$. So $a_0=b_0$ and $a_3=b_3$, and $0,3\notin\mathcal A$. This proves \eqref{eq:mid3}.

\emph{Conclusion.} An exclusive column of a non-midpoint colour belongs to an index in $\mathcal A\setminus\mathcal M$. Suppose there are two such
indices. By \eqref{eq:mid3} they do not differ by $\pm2$, so they are $i,i+1$ for some $i$. Apply \eqref{eq:mid3} to $j=i+1$: as $j-1=i\in\mathcal A$, we get
$i+3\in\mathcal M\subseteq\mathcal A$. Apply it to $j=i+3$: as $j+2=i\in\mathcal A$, we get $i\in\mathcal M$, a contradiction. So at most one non-midpoint colour
has an exclusive column. \qed

\section*{Declarations}
\paragraph{Data and code availability.} The formal proof, the certificates and the programs and data that produce
them are in the repository \url{https://github.com/stksk310/NS-P20-Lean}, under the Apache License 2.0. Version 1.0.0 is archived at doi:\href{https://doi.org/10.5281/zenodo.25547083}{10.5281/zenodo.25547083}.

\paragraph{Use of AI tools.} The research reported here was carried out with extensive use
of AI systems: ChatGPT (OpenAI), Claude (Anthropic) and Google Antigravity were used to find and to
shorten proofs, to write the Lean code and the certificate generators, and to draft this text. The author selected the problem,
set the direction and the priorities of the work, and directed and coordinated the AI systems. For the correctness of Theorem~\ref{thm:main} we
rely on the Lean kernel and not on the output of these systems. The author takes full responsibility for the content.

\paragraph{Funding and competing interests.} This research received no external funding. The author declares no competing interests.

\end{document}